\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{microtype,enumitem,tikz,fancyhdr}
\usetikzlibrary{arrows.meta,decorations.markings}
\usepackage[textwidth=152.5mm,textheight=230.3mm,top=33.6mm,headheight=14pt,headsep=9pt,footskip=18pt]{geometry}
\usepackage[unicode,pdfencoding=auto]{hyperref}
\definecolor{ink}{HTML}{17365F}
\definecolor{accent}{HTML}{165DB3}
\hypersetup{pdftitle={Distinguishing slice disks with the same boundary kernel},
  pdfsubject={Slice disks, local knotting and extensions of representations},
  pdfauthor={Yukun Ge},colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent}
\title{Distinguishing slice disks\\[3pt]with the same boundary kernel}
\author{Yukun Ge\\[2pt]{\small Dyson School of Design Engineering, Imperial College London}}
\date{}
\fancypagestyle{front}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{front}%
  \begingroup\centering
    {\LARGE\bfseries\@title\par}
    \vspace{8pt}
    {\large\@author\par}
  \endgroup
  \vspace{2pt}}
\makeatother
\newtheorem{thm}{Theorem}[section]
\newtheorem*{squarepair}{Proposition A}
\newtheorem*{separateprop}{Supplementary proposition}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\theoremstyle{definition}

\newtheorem{ex}[thm]{Example}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\A}{\mathcal A}
\newcommand{\I}{\mathcal I}
\newcommand{\B}{\mathcal B}
\newcommand{\X}{\mathcal X}
\newcommand{\E}{\mathcal E}
\newcommand{\D}{\mathcal D}

\newcommand{\Lau}{\Lambda}
\newcommand{\HFK}{\widehat{\mathrm{HFK}}}
\newcommand{\nn}[1]{\langle\!\langle #1\rangle\!\rangle}
\newcommand{\wt}[1]{\widetilde{#1}}
\newcommand{\into}{\hookrightarrow}
\newcommand{\onto}{\twoheadrightarrow}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Epi}{Epi}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\br}{br}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv~#1}}
\newcommand{\refdoi}[2]{\href{https://doi.org/#1}{#2}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.2em,itemsep=2pt,topsep=4pt,parsep=0pt}
\ifdefined\pdfglyphtounicode
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{angbracketleftbig}{27E8}
\pdfglyphtounicode{angbracketleftBig}{27E8}
\pdfglyphtounicode{angbracketleftbigg}{27E8}
\pdfglyphtounicode{angbracketleftBigg}{27E8}
\pdfglyphtounicode{angbracketrightbig}{27E9}
\pdfglyphtounicode{angbracketrightBig}{27E9}
\pdfglyphtounicode{angbracketrightbigg}{27E9}
\pdfglyphtounicode{angbracketrightBigg}{27E9}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{uniondisplay}{22C3}
\pdfglyphtounicode{uniontext}{22C3}
\pdfglyphtounicode{intersectiondisplay}{22C2}
\pdfglyphtounicode{intersectiontext}{22C2}
\pdfglyphtounicode{circleplusdisplay}{2A01}
\pdfglyphtounicode{circleplustext}{2A01}
\fi

\begin{document}
\maketitle
\begin{abstract}
\noindent
We propose an affirmative answer to Meier and Miller's Question~1.6.
Two smooth disks for the square knot have the same kernel on fundamental
groups, yet a representation into the symmetric group on three letters
extends over only one of them. This distinction survives local knotting
and boundary motion. More generally, starting with any smooth slice disk
whose boundary has nonunit Alexander polynomial, we construct infinitely
many pairwise inequivalent disks with its kernel and marked knot Floer
element. Divisibility in the rational Alexander module distinguishes them.
For $J\#(-J)$ with $J$ nontrivial, a second family preserves even the
integral Alexander module map and any fixed derived quotient. We separate
its members by prescribing which finite~group~representations~extend.
\end{abstract}

\section{Introduction}\label{sec:intro}
Let $D$ be a smooth, properly embedded disk in $B^4$ with boundary the knot
$K\subset S^3$. Write $X_K$ and $X_D$ for the exteriors. We study the inclusion and its kernel
\[
 i_D\colon G_K=\pi_1(X_K)\longrightarrow G_D=\pi_1(X_D),
 \qquad N_D=\ker i_D .
\]
Fix the boundary, a basepoint and a positive meridian $\mu$. In the locally flat category we use complements throughout. In the smooth case radial expansion in compatible tubular neighborhoods identifies their groups and inclusion maps with those of the exteriors. The choice of path to the target basepoint does not affect $N_D$. A disk is \emph{homotopy-ribbon} if $i_D$ is onto. A
\emph{ribbon} disk admits a radial Morse presentation without interior
maxima. Reading exterior handles inward shows that every ribbon disk is homotopy-ribbon.

Two disks are isotopic modulo local knotting if one can take an interior
connected sum of each with a possibly different $2$-knot and then
isotope the resulting disks \cite[Definition 2.1]{MM}. We use
\emph{topological LK-equivalence} to allow locally flat $2$-spheres in
$S^4$ and ambient topological isotopy. We allow boundary motion in this equivalence, but compare kernels and Floer elements using the fixed boundary.

Miller and Powell \cite[Proposition 6.1]{MP} proved that local knotting
preserves $N_D$. Meier and Miller \cite[Question 1.6]{MM} ask whether
equal kernels can occur for two disks that remain topologically
nonisotopic relative to the boundary after local knotting. The kernel determines
the abstract image $G_K/N_D$. Whether a representation of that image
extends over $G_D$ also depends on the inclusion of the image in $G_D$.

\phantomsection\label{pair:statement}
\begin{squarepair}[A pair for Question 1.6]
The square knot bounds two smooth disks $D_0,D_1$ with
$N_{D_0}=N_{D_1}$ that are topologically LK-inequivalent. This holds
even if the boundary is allowed to move.
\end{squarepair}

The proof on page~\pageref{pair:proof} uses one band and one
$\mathfrak S_3$ representation. It is independent of the Floer and
Alexander module calculations and of both infinite families. Appendix~\hyperref[app:v9]{T} gives the formal hypotheses.
The square knot already bounds the ribbon disk $D_0$. The
slice--ribbon conjecture asks for the existence of a ribbon disk
for each slice knot and remains a separate question.

\clearpage
\subsection{The square knot and one representation}\label{pair:proof}
\begin{proof}[Proof of Proposition A]
Let $T^\circ$ be a trefoil arc in a ball, obtained by deleting a small
trivial arc from the right-handed trefoil $T$. The product disk
$D_0=T^\circ\times[0,1]$ in $B^3\times[0,1]$, with corners rounded,
has boundary $K=T\#(-T)$ \cite[\S3]{MM}. Its exterior retracts to one
end. Restoring the trivial arc exterior along an annulus preserves the
group, since that annulus induces an isomorphism on the added side.
Thus $i_0=i_{D_0}$ maps onto
\[
 G=G_{D_0}\cong G_T=\langle\mu,\nu\mid \mu\nu\mu=\nu\mu\nu\rangle.
\]
Use that end to lift the two meridians to $G_K$. Let $G'=[G,G]$.
For a word $R$, write $\nn{R}$ for its normal closure. Set
\[
 u=\nu\mu^{-1},\qquad z_i=\mu^i(x\mu^{-1})\mu^{-i},
 \qquad w=z_1u .
\]
By the group calculation in Lemma~\ref{lem:geometry}, a band with
this word followed by the reversed concordance gives a smooth disk
$D_1=D_0(w)$ with
\[
 G_{D_1}=(G*\langle x\rangle)/\nn{xw\mu^{-1}w^{-1}},
 \qquad i_1=j i_0 .
\]
Here $j$ is the old-factor map. In brief, a birth adds $x$ and a saddle
identifies $x$ with $w\mu w^{-1}$. The knot group at the outgoing end
maps onto the concordance exterior group, so gluing its reflection
identifies both copies of the latter group. Reflected basing paths
then give the same map at the two ends. This last step identifies
the actual boundary map $i_1$, essential for testing extension.

\smallskip\noindent\emph{Equality of kernels.}
We specialize Lemma~\ref{lem:embed}(i). In the exponent
kernel presentation \eqref{eq:shift}, put $u_i=\mu^iu\mu^{-i}$.
The relations over $G'$ are
$z_i=w_iw_{i+1}^{-1}$ with $w_i=z_{i+1}u_i$.
Indeed $x=z_0\mu$ gives $z_0=w_0w_1^{-1}$, and conjugation
by $\mu$ shifts all indices up by one. If $h\in G'$ dies, a word
expressing it as a product of conjugates of
relators and their inverses uses only finitely many indices, say
$a\le i\le b$. Set $z_i=1$ for $i>b$ and solve the relations downwards
to $a$ inside $G'$. Set unused generators to $1$. This evaluation fixes
$G'$ and kills all the relators used, so $h=1$. The exponent map
detects the remaining old elements. Thus $j$ is injective and
$N_{D_1}=N_{D_0}$.

\smallskip\noindent\emph{Failure of extension.}
In $\mathfrak S_3=\langle r,s\mid r^3=s^2=1,\ srs=r^{-1}\rangle$
take $q(\mu)=s$ and $q(\nu)=rs$. Both sides of the braid relation
map to $r^{-1}s$. The boundary map $q i_0$ factors through the common
quotient. An extension over $G_{D_1}$ must restrict to $q$ on $G$
because $i_0$ is onto. It must send $x$ to a conjugate $r^a s$ of
$s$. Then $u,z_1,w$ map to $r,r^{-a},r^{1-a}$ respectively, and
$x=w\mu w^{-1}$ forces
\[
 a\equiv 2(1-a)\pmod 3,\qquad\text{hence}\qquad 0\equiv 2\pmod 3.
\]

\noindent\emph{Local knotting.}
Every representation killing $N_{D_0}$ extends across the surjection
$i_0$. The preceding one kills $N_{D_1}$ and fails to extend.
To see why this distinction persists, recall that
local knotting gives a meridional amalgam containing the old group as a
retract (Lemma~\ref{lem:lk}). The new boundary map factors through
the inclusion of that retract. Thus its kernel is unchanged, and
restriction and composition with the retraction preserve the set of
extendible boundary maps in both directions. A boundary homeomorphism
induced by a homeomorphism of pairs simply relabels all these maps by
one bijection. Consequently no choices of the two local knots can
make the pairs homeomorphic, even with boundary motion. In particular
there is no isotopy relative to the boundary.
\end{proof}

\clearpage
\subsection{Infinite families}
Fix a decoration $P$ on $K$ and write $t_D=t_{D,P}$ for the
image of the unknot generator under the punctured disk map
\cite[\S4]{JZ}. All comparisons use this decoration.

\begin{thm}\label{thm:alex}
Let $D$ be any smooth slice disk for $K$ with
$\Delta_K\ne 1$ up to units. There are infinitely many smooth disks $D_k$
for $K$ such that
\begin{enumerate}
\item $N_{D_k}=N_D$ in $G_K$ and $t_{D_k}=t_D$ in the marked $\HFK(K;\F_2)$,
\item the $D_k$ are pairwise topologically LK-inequivalent, and
\item no $D_k$ is topologically LK-equivalent to a locally flat
homotopy-ribbon disk.
\end{enumerate}
Each disk is obtained by adding one minimum, two saddles and one maximum to $D$.
\end{thm}

When $D$ is ribbon each new disk has a presentation with one maximum.
A presentation with no maxima would make it ribbon, contrary to (iii).

\begin{cor}\label{cor:61}
For $K=6_1$ and for $K=\#^m 9_{46}$ with $m\ge 1$, the set $\D(K)$ of
smooth disk classes relative to the boundary modulo local knotting is
infinite. Infinitely many classes lie outside the image of the map
$\iota_K$ from homotopy-ribbon disks in \cite[\S1.1]{MM}.
\end{cor}
\begin{proof}
We use the corrected identifications in \cite[Lemma~1]{FTc}
for the family of \cite[\S7]{FT}. The ribbon knots $K(-2)=6_1$ and
$K(0)=9_{46}$ have Seifert matrices $V_{-2}$ and $V_0$, where
\[
 V_n=\begin{pmatrix} n&2\\1&0\end{pmatrix},\qquad
 \det(tV_n-V_n^T)=-(2t-1)(t-2)=t(t-2)(t^{-1}-2).
\]
The polynomial is a nonunit. Boundary connected sum of the disks and
multiplicativity give the nonunit condition for $\#^m9_{46}$ as well.
Apply Theorem~\ref{thm:alex} and restrict the equivalence relation.
\end{proof}
This corollary would contradict the finiteness conjecture for $\D(K)$ immediately
following Question 1.4 of \cite{MM}. Question 1.4 itself asks about
finiteness of the \emph{image} of $\iota_K$ and is left open here.

\subsection{Preserving the Alexander map}
Write $G^{(0)}=G$, $G^{(j+1)}=[G^{(j)},G^{(j)}]$ and
$G'=G^{(1)}$. The integral Alexander module is $G'/G''$ with the
action of $t$ given by conjugation by a meridian.
The next theorem also applies when $\Delta_J=1$.

\begin{thm}\label{thm:prod}
For a nontrivial knot $J$ with reverse mirror $-J$, let $K=J\#(-J)$ and let $D_0$ be its
product ribbon disk. For each fixed $d\ge 2$ there are infinitely many
smooth disks $E_n$ satisfying \textup{(i)--(iii)} of
Theorem~\ref{thm:alex} with $D=D_0$. In addition, there are injections
$j_n\colon G_{D_0}\into G_{E_n}$ satisfying $i_{E_n}=j_n i_{D_0}$ and
inducing isomorphisms
\[
 G_{D_0}/G_{D_0}^{(d)}
 \ \xrightarrow{\ \cong\ }\ G_{E_n}/G_{E_n}^{(d)}.
\]
In particular the integral Alexander modules are isomorphic compatibly
with the full maps from the knot. Each $E_n$ has minimum possible
number of maxima equal to one. If $\Delta_J=1$, one family works for all
$d$ simultaneously.
\end{thm}

One can also require, for any preassigned bound $B$, that every boundary
representation into a group of order at most $B$ extend over $E_n$ exactly
when it extends over $D_0$. Larger finite groups separate the disks.
The precise prescription of extendible representations is
Theorem~\ref{thm:prescribe}.

\subsection{Relation to earlier work}
Meier and Miller \cite[Theorem 3.2]{MM} already produce infinitely many
classes relative to the boundary for $J\#(-J)$ by varying the kernel.
Their classification for generalized square knots concerns fibered
homotopy-ribbon disks. Conway's result
\cite[Corollary 1.8]{Con} assumes two homotopy-ribbon disks with
aspherical exteriors and conditions on a common group. Our new disks have nonsurjective boundary maps.
Park and Powell \cite{PP} study surjectivity on integral Alexander
modules in a ribbon obstruction. Here the position of the boundary
image in the rational module detects local knotting classes even when
the kernel is fixed. The finite group construction separates disks with identical Alexander maps.

We use the doubled ribbon concordance from Zemke's proof of Floer
injectivity \cite{Z}. Dix \cite[Example~3.2.2]{Dix} exhibited a failure
of extension into $\mathrm{SL}_2(\mathbb C)$ for a trefoil concordance.
The relative group presentation in Proposition~A agrees with his after
a change of generators, as shown in Example~\ref{ex:cyclic}. We apply
a finite target to a pair of disk boundary maps and prove that the
obstruction persists under local knotting.

Section~\ref{sec:double} supplies the marked group calculation and the
injection. Section~\ref{sec:small} proves invariance and gives an
$\mathfrak S_4$ example preserving the integral Alexander map.
Sections~\ref{sec:height} and~\ref{sec:finite} prove the two family
results separately. Section~\ref{sec:a5} gives a disk first detected
at order $60$. Section~\ref{sec:scope} compares the examples and
includes a separate argument relating height to finite detection.

\section{A band and its reverse}\label{sec:double}
Set $G=G_D$ and use $\mu$ also for its image in $G$.
Both $G_K$ and $G$ have infinite cyclic abelianization generated by
the meridian, by Alexander duality. We compose paths in traversal order.

\begin{lem}[The exterior of the double]\label{lem:geometry}
For any $w\in G_K*\langle x\rangle$, a ribbon concordance $R$ from
$K$ to a knot $L$ with one birth and one saddle can be chosen so that
appending $R$ and its time reverse $\bar R$ to $D$ gives a disk $D(w)$
with
\begin{equation}\label{eq:pres}
 G_{D(w)}\cong
 (G*\langle x\rangle)/\nn{xw\mu^{-1}w^{-1}},
 \qquad i_{D(w)}=j i_D .
\end{equation}
Here $j$ is the natural homomorphism from $G$, and the old coefficients
in $w$ are mapped by $i_D$. With matching markings,
$t_{D(w)}=t_D$.
\end{lem}

\begin{proof}
\emph{Based paths and the attaching word.}
Create a split unknot $U$ in a ball disjoint from $K$ and its basing
path. The split sphere and a path through it give the link group
$G_K*\langle x\rangle$. The birth adds a free generator to the
exterior, and the split level includes by this same free product.
Choose paths $\alpha_x,\alpha_\mu$ from $*$ to $p_x,p_\mu$ on the
new and old peripheral tori, respectively, compatible with the
splitting. Let $m_x,m_\mu$ be the local positive meridians, so
\[
 x=[\alpha_x m_x\alpha_x^{-1}],\qquad
 \mu=[\alpha_\mu m_\mu\alpha_\mu^{-1}].
\]
Represent $\alpha_x^{-1}w\alpha_\mu$ by an arc $\gamma$ from
$p_x$ to $p_\mu$, as in Figure~\ref{fig:paths}. More precisely,
choose a path in that relative homotopy class, move its interior off
the tori and fix short end collars. Relative general position gives a
smooth embedded arc because $1+1<3$. Extend the ends radially to the
link. A sufficiently narrow band along the core misses the link
except at its attaching arcs. Orient $U$ and choose the ends
compatibly with oriented fusion. The normal plane bundle over the
interval is trivial, so the end directions extend.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,thick,font=\small]
\tikzset{along/.style={postaction={decorate},decoration={markings,mark=at position .52 with {\arrow[scale=1.45]{stealth}}}}}
\coordinate (x) at (0,0);\coordinate (o) at (3.15,1.16);\coordinate (m) at (6.30,0);
\draw[ink,along] (o) -- node[above left] {$\alpha_x$} (x);
\draw[ink,along] (o) -- node[above right] {$\alpha_\mu$} (m);
\draw[accent,along,line width=1.1pt] (x) -- node[above] {$\gamma$} (m);
\foreach \pt/\side in {x/-1,m/1}{
  \begin{scope}[shift={(\pt)},xscale=\side]
    \draw[ink,line width=.88pt,line cap=round]
      (.74,-.105) -- (.74,-.145)
      .. controls (.74,-.40) and (.25,-.44) .. (0,0);
    \draw[ink,line width=.88pt,-{Stealth[length=2.45mm,width=2.25mm,inset=.44mm]}]
      (0,0) .. controls (.25,.44) and (.74,.40) .. (.74,.145)
      -- (.74,-.105);
  \end{scope}
}
\node[left] at (-.88,.035) {$m_x$};\node[right] at (7.18,.035) {$m_\mu$};
\foreach \p in {o,x,m} \fill[ink] (\p) circle (1.6pt);
\node[above] at (o) {$*$};
\node[below,xshift=2.6pt] at (x) {$p_x$};\node[below,xshift=-2.6pt] at (m) {$p_\mu$};
\node[align=left,anchor=west] at (8.48,.75) {$w=[\alpha_x\gamma\alpha_\mu^{-1}]$};
\node[align=left,anchor=west] at (8.48,.12) {From the new component};
\node[align=left,anchor=west] at (8.48,-.30) {to the old component.};
\end{tikzpicture}
\caption{\small Based paths for the band word. The two loops stand for
positive meridians in their oriented normal planes. The diagram records
the marking, leaving the embedding of the band unspecified.}
\label{fig:paths}
\end{figure}

The saddle adds a single exterior $2$-handle
\cite[Chapter~2, Figure~2.2]{Dix}. To read its attaching curve,
take the annulus of normal meridian circles over the core of the
saddle. A parallel of the core transports one positive meridian
to the other. Cutting this annulus open along that parallel
gives the based attaching word, up to orientation,
\[
 [\alpha_x m_x\gamma m_\mu^{-1}\gamma^{-1}\alpha_x^{-1}]
 =xw\mu^{-1}w^{-1},\qquad w=[\alpha_x\gamma\alpha_\mu^{-1}].
\]
Changing the end parallels by meridian powers replaces $w$ by
$x^a w\mu^b$ and conjugates the relator by $x^a$. Reversing the
entire attaching loop also preserves its normal closure.
Inverting $w$ alone can change the extension test
(Example~\ref{ex:cyclic}). The oriented trace is connected with two
boundary components and Euler characteristic zero, hence an annulus.
We write $D(w)$ for a chosen realization without asserting uniqueness
up to isotopy.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,thick,>=stealth,font=\small]
\draw[black!35,densely dashed] (6.30,-.26)--(6.30,2.04);
\draw[ink,line width=1.05pt] (0,1.25)--(2.8,1.25)
 .. controls (3.4,1.25) and (3.85,.82) .. (4.32,.82)
 --(8.28,.82) .. controls (8.75,.82) and (9.2,1.25) .. (9.8,1.25)--(12.6,1.25);
\draw[accent,line width=1.05pt] (1.28,.32)--(2.8,.32)
 .. controls (3.4,.32) and (3.85,.82) .. (4.32,.82)
 (8.28,.82) .. controls (8.75,.82) and (9.2,.32) .. (9.8,.32)--(11.32,.32);
\foreach \a/\b in {1.28/.32,4.32/.82,8.28/.82,11.32/.32}
 \fill[ink] (\a,\b) circle(2pt);
\node[above] at (.3,1.25) {$K$};
\node[above] at (2.46,1.25) {$K$};
\node[above] at (10.14,1.25) {$K$};
\node[above] at (12.3,1.25) {$K$};
\node[below,accent] at (2.5,.32) {$U$};
\node[below,accent] at (10.1,.32) {$U$};
\node[above,fill=white,inner sep=2pt] at (6.3,.94) {$L$};
\node[below,font=\small] at (1.28,.22) {birth};
\node[below,font=\small] at (11.32,.22) {death};
\node[below,font=\small] at (4.32,.66) {fusion};
\node[below,font=\small] at (8.28,.66) {fission};
\draw[->,thin,ink] (.12,2.05)--node[midway,fill=white] {$R$} (6.05,2.05);
\draw[->,thin,ink] (6.55,2.05)--node[midway,fill=white] {$\bar R$} (12.48,2.05);
\end{tikzpicture}
\caption{\small The component graph of the collar, read from left to right.
Each edge records a link component. Reflection fixes the middle exterior
$X_L$ pointwise. The band word specifies the embedding at the fusion.}
\label{fig:movie}
\end{figure}

\smallskip\noindent\emph{The free boundary.}
Let $G_R$ be the group of the exterior of $R$. From the $L$ end
the relative handles have indices $2$ and $3$, so $G_L\onto G_R$.
Glue to the time reverse by the identity on $X_L$ and base the
double there. Reflection identifies the two maps from $G_L$.
Van Kampen gives the fold
\[
  G_R*_{G_L}G_R \longrightarrow G_R .
\]
It is an isomorphism. The pushout relations identify the two copies
of every element by surjectivity from $G_L$, so either inclusion
inverts the fold. Use a path from the middle to the first $K$ end and
its reflection to the second. Both based end maps now equal the
same homomorphism $a\colon G_K\to G_R$.

Gluing the first end to $X_D$ gives the pushout of $a$ and $i_D$.
In the relative presentation this substitutes the old coefficients
by $i_D$, giving
\[
 V=(i_D*\id)(w),\qquad
 Q=(G*\langle x\rangle)/\nn{xV\mu^{-1}V^{-1}}.
\]
Write $j\colon G\to Q$ and $b\colon G_R\to Q$ for the structure
maps. The free end induces $ba$, which equals $ji_D$ by the pushout
identity. This proves both assertions in \eqref{eq:pres} without
assuming surjectivity of $i_D$.

\smallskip\noindent\emph{The decorated map.}
Puncture $D$ in a standard ball to obtain the decorated concordance
$C_D$ defining $t_{D,P}$ \cite[\S4]{JZ}. Use two parallel dividing
arcs on $R$ and their reflections on $\bar R$, returning to the
same decoration $P$. The two constructions of the hat cobordism
map agree by \cite[Theorem~1.4]{JZc}. Functoriality and the reverse
identity \cite[proof of Theorem~1.1, equation~(9) in the preprint]{Z}
give
\[
 t_{D(w),P}=F_{\bar R}F_R F_{C_D}(1)=F_{C_D}(1)=t_{D,P}.\qedhere
\]
\end{proof}

\subsection{When the old group embeds}
The pushout in Lemma~\ref{lem:geometry} need not preserve an injection
by formal properties alone. We prove injectivity for two classes of words.
Our proof imposes no residual finiteness condition on the disk group.

Let $H=G'$, put $z=x\mu^{-1}$, and write
\[
 z_i=\mu^i z\mu^{-i},\qquad h_i=\mu^i h\mu^{-i}\quad(h\in H).
\]
In $G*\langle z\rangle$ the kernel of the exponent map sending $\mu$
to $1$ and $z$ to $0$ is
$P=H*F(z_i\mid i\in\Z)$. Indeed the semidirect product of this free
product by the shift $\sigma$, acting on $H$ by conjugation by $\mu$,
recovers $G*\langle z\rangle$ by identifying $z_0$ with $z$.
Suppose the evaluated word $w$ has exponent zero and put
$w_i=\sigma^i(w)$. Substituting $x=z\mu$ in \eqref{eq:pres} gives
$z=w\mu w^{-1}\mu^{-1}=w_0 w_1^{-1}$. Hence
\begin{equation}\label{eq:shift}
 G_{D(w)}\cong
 \left(P/\nn{ z_i w_{i+1}w_i^{-1}\mid i\in\Z}\right)
       \rtimes_\sigma\langle\mu\rangle .
\end{equation}
The normal closure inside $P$ on the right is shift invariant, so these
are all the relations required in the exponent kernel.

\begin{lem}\label{lem:embed}
In either of the following cases $j$ in \eqref{eq:pres} is injective.
\begin{enumerate}
\item $w$ belongs to the subgroup generated by $H$ and $z_i$ with $i\ge 1$.
\item $w=z_0^{c_0}z_1^{c_1}\cdots z_r^{c_r}b$, where $b\in H$,
$r\ge 0$, $c_i\in\Z$ and $c_r\ne 0$.
\end{enumerate}
Consequently $N_{D(w)}=N_D$.
\end{lem}
\begin{proof}
If $h\in H$ dies in \eqref{eq:shift}, it is a finite product in $P$ of
conjugates of shifted relators and their inverses. Choose an interval
$[a,B]$ containing all their indices. It suffices to give values for the
$z_i$ in some group containing $H$ injectively so that
\begin{equation}\label{eq:interval}
 z_i w_{i+1}=w_i \qquad(a\le i\le B).
\end{equation}
This defines a homomorphism on $P$ fixing the embedded copy of $H$
and killing the relevant relators. It forces $h=1$. There is no need
for the assignments to respect the shift. The exponent map detects
all old elements outside $H$.

In case (i) put all $z_i=1$ for $i>B$ and solve
$z_i=w_iw_{i+1}^{-1}$ downwards from $B$ to $a$. Both words on the
right involve only indices greater than $i$.

In case (ii) begin with $z_a,\ldots,z_{a+r}=1$ and solve upwards.
At step $i$ the only unknown is $z_{i+r+1}$, which occurs in a single
block of exponent $c_r$ in $w_{i+1}$. Moving known factors to the two
sides gives $z_{i+r+1}^{c_r}=g$ in the group constructed so far.
To adjoin a root, embed any current group $L$ diagonally in
$L^m\rtimes C_m$ with $m=|c_r|$, where a generator $\tau$ cyclically
permutes the factors. Then
\[
 \big((g,1,\ldots,1)\tau\big)^m=(g,\ldots,g).
\]
Use the inverse of this root if $c_r<0$. The diagonal embedding
preserves all previous equations. After finitely many steps we have
\eqref{eq:interval}. In both cases unused variables may be sent to $1$.
The kernel equality follows from $i_{D(w)}=ji_D$.
\end{proof}

\section{Extension from the boundary image}\label{sec:small}
For a finite group $F$ define two sets of actual homomorphisms
\[
 \B_F(D)=\{\rho\in\Hom(G_K,F)\mid N_D\subseteq\ker\rho\},\qquad
 \X_F(D)=\{f i_D\mid f\in\Hom(G_D,F)\}.
\]
The first set consists of maps factoring through the boundary image,
and the second is the subset of maps extending to the whole disk group.
Define
\begin{equation}\label{eq:defect}
 e_F(D)=|\B_F(D)\setminus\X_F(D)|,\qquad
 \omega(D)=\min\{|F|\mid e_F(D)>0\},
\end{equation}
with minimum $\infty$ for the empty set. The count $e_F$ concerns distinct boundary maps. It does not count their extensions.

\begin{lem}\label{lem:lk}
Both $e_F$ and $\omega$ are invariant under topological LK-equivalence.
They take the values $0$ and $\infty$, respectively, on every
homotopy-ribbon disk.
\end{lem}
\begin{proof}
Take a locally flat $2$-knot $S\subset S^4$.
Choose a standard ball pair $(B^4,B^2)$ at each summing point,
away from the disk boundary. Radial projection retracts the
complement of the flat disk in the ball onto the complement of the
equatorial circle in its boundary. Their common group is infinite
cyclic, generated by a meridian. Taking collars, van Kampen first
shows that removing the interior of each summing ball preserves the
corresponding complement group. Gluing the punctured pairs with
compatible meridian signs then gives
\begin{equation}\label{eq:amalgam}
 G_{D\#S}=G_D*_{\langle\mu\rangle}G_S,\qquad
 i_{D\#S}=\ell i_D ,
\end{equation}
where $\ell$ is the old structure map. Compare
\cite[Proposition~6.1]{MP}. This argument uses only the local flat
charts at the summing points.

The identity on $G_D$ and the meridional abelianization
$G_S\to\Z\to G_D$, $1\mapsto\mu$, agree on the shared subgroup.
They induce a retraction $r$ with $r\ell=\id_{G_D}$. In particular
$N_{D\#S}=N_D$. Composing an extension with $r$ gives one after
summing, and restricting along $\ell$ gives one before summing.
Thus $\X_F$ is unchanged as a set of boundary maps. This argument
does not count the possible extensions of an individual map.

For a homeomorphism of pairs, choose compatible basepoint paths
so that the induced isomorphisms $a$ on boundary groups and $b$
on disk groups satisfy $b i_D=i_{D'}a$. Precomposition by $a$
carries both $\B_F(D')$ and $\X_F(D')$ bijectively to their
counterparts for $D$. Indeed $a(N_D)=N_{D'}$ and
$(f i_{D'})a=(fb)i_D$. Independent sums and boundary motion
therefore preserve \eqref{eq:defect}. Finally, if $i_D$ is onto,
the quotient property gives $\X_F(D)=\B_F(D)$.
\end{proof}

\begin{lem}\label{lem:solv}
Let $d\ge2$ and suppose $w$ belongs to the $(d-1)$st derived subgroup
of the exponent kernel $P$ before taking the quotient in
\eqref{eq:shift}. Then $j$ induces an isomorphism
$G/G^{(d)}\to G_{D(w)}/G_{D(w)}^{(d)}$ compatible with the
boundary maps.
\end{lem}
\begin{proof}
Write $G^+=G_{D(w)}$. The image of $P$ lies in $(G^+)'$, so $w$
dies in $G^+/(G^+)^{(d)}$. There $x=\mu$ by \eqref{eq:pres}, proving
surjectivity. Let $s\colon G*\langle x\rangle\to G/G^{(d)}$
be the quotient on $G$ with $s(x)=\bar\mu$. Since $s(z_i)=1$
and $s(H)\subseteq(G/G^{(d)})'$, we have
$s(P^{(d-1)})\subseteq (G/G^{(d)})^{(d)}=1$. Thus $s(w)=1$ and
$s$ kills the attaching relator. It factors through $G^+$ and
then through $G^+/(G^+)^{(d)}$, giving a left inverse and hence
the inverse. For $d=2$, taking commutator subgroups of these
metabelian quotients identifies the integral Alexander modules,
including the meridian action.
\end{proof}

\paragraph{Compact connected targets.}
For comparison, every homomorphism $G\to L$ into a compact connected
Lie group extends across \eqref{eq:pres}, for \emph{any} word $w$.
This is the one-equation degree argument of Gerstenhaber and Rothaus
\cite{GR}, used in ribbon concordance by Agol \cite{Ag}.
Write $M$ for the meridian image and $W(X)$ for the evaluation with
$x\mapsto X$. The self-map of $L$ given by
\[
 X\longmapsto XW(X)M^{-1}W(X)^{-1}
\]
is homotopic to the identity by moving the displayed constant $M^{-1}$
to $1$. The degree is one, so the map hits $1$. This gives the
extension. In particular, for residually finite $G$ this gives another
proof of injectivity of $j$, since finite groups embed in unitary groups
via permutation matrices. The extension in a unitary group need not
land in the original finite subgroup.

\subsection{A two-case calculation for the square knot}
Use the product disk $D_0$ from Proposition~A. The same product
description for any $J$ gives a ribbon disk for $J\#(-J)$ with
group $G_J$. Either end of the product supplies a subgroup of the
boundary group mapping isomorphically to the disk group.

For the right-handed trefoil $J=T$ take the usual two meridians in one end, with
\[
 G_{D_0}=\langle\mu,\nu\mid\mu\nu\mu=\nu\mu\nu\rangle,\qquad
 u=\nu\mu^{-1},\quad v=\mu u\mu^{-1},\quad z_1=\mu(x\mu^{-1})\mu^{-1}.
\]
Use these boundary lifts throughout, and write $[a,b]=aba^{-1}b^{-1}$.

\begin{prop}\label{prop:s4}
The square knot disks $D_0$ and
$E=D_0\big([z_1,u][u,v]\big)$ have the same $N_D$, the same marked
Floer element and isomorphic integral Alexander module maps.
Nevertheless $e_{\mathfrak S_4}(D_0)=0$ and
$e_{\mathfrak S_4}(E)=24$. In particular $E$ is topologically
LK-inequivalent to every homotopy-ribbon disk.
\end{prop}
\begin{proof}
Lemmas~\ref{lem:geometry}, \ref{lem:embed}(i) and \ref{lem:solv}
with $d=2$ give the equalities, since both commutators are in $P'$.
Map $\mu,\nu$ to $M=(1234)$ and $N=(1243)$, multiplying permutations
rightmost first. Direct multiplication gives $MNM=NMN$,
$U=NM^{-1}=(134)$ and $V=MUM^{-1}=(124)$. The group generated by
$U,V$ is transitive and a point stabilizer contains a $3$-cycle, so
it is $\mathfrak A_4$. Together with $M$ it generates $\mathfrak S_4$.

An extension of the induced boundary representation must restrict to
this map on $G_{D_0}$ by surjectivity. If $X$ is the value of $x$, put
$Z=M(XM^{-1})M^{-1}$ and $W=[Z,U][U,V]$. We require
$X=WMW^{-1}$. In particular $X$ is a $4$-cycle, so $Z$ is even.
Hence $W$ belongs to the Klein four group
$\mathfrak A_4'$. This group centralizes $M^2$, and the only
$4$-cycles squaring to $M^2$ are $M$ and $M^{-1}$. For
$C=(14)(23)=[U,V]$ the two substitutions are
\[
\begin{array}{ccccc}
\toprule
 X&Z&[Z,U]&W&WMW^{-1}\\ \midrule
 M&1&1&C&M^{-1}\\
 M^{-1}&M^2&C&1&M\\ \bottomrule
\end{array}
\]
Neither solves the equation.

For the exact count, every proper subgroup of $\mathfrak S_4$ is
metabelian. The subgroup of order $12$ is $\mathfrak A_4$, those
of order $8$ are dihedral, and the smaller orders are at most $6$.
A map with metabelian image extends by Lemma~\ref{lem:solv}.
In an epimorphism the two generators are conjugate and odd. Two
transpositions cannot generate $\mathfrak S_4$, so both are $4$-cycles.
For each of six choices for the first there are at most four
noncommuting choices for the second. Simultaneous conjugation of
$(M,N)$ already gives $24$ pairs, since its centralizer is trivial.
All are obstructed. The identification of $\B_{\mathfrak S_4}(E)$
with $\Hom(G_{D_0},\mathfrak S_4)$ follows from kernel equality and
surjectivity for $D_0$. Apply Lemma~\ref{lem:lk}.
\end{proof}

\section{Divisibility of the boundary image}\label{sec:height}
Set $\Lau=\Q[t,t^{-1}]$, a principal ideal domain. Denote by
$\A_D=(G_D'/G_D'')\otimes_\Z\Q$ the rational Alexander module and
write $\A_K$ likewise. The marked submodule is
$\I_D=\im(\A_K\to\A_D)$. We recall the standard dimension calculation
for clarity, since the disk need not be homotopy-ribbon.

\begin{lem}\label{lem:half}
For every smooth slice disk the module $\A_D$ is finitely generated
torsion over $\Lau$, and
\[
 \dim_\Q\I_D=\tfrac12\dim_\Q\A_K
            =\tfrac12\br(\Delta_K),
\]
where breadth is the difference between the largest and smallest
exponents with nonzero coefficient.
\end{lem}
\begin{proof}
Use the meridional infinite cyclic covers and write $H_i(-;\Lau)$
for their rational homology. The exterior $X=X_D$ is a homology
circle of finite CW type. The exact sequence for multiplication by
$t-1$ on its cover chains shows that $t-1$ acts bijectively on
$H_i(X;\Lau)$ for $i>0$. At $i=1$ use that the connecting map
$H_1(X;\Q)\to H_0(X;\Lau)$ is an isomorphism, as seen on a
meridian. Finite generation over $\Lau$ and surjectivity of $t-1$
exclude any free summand.

The boundary $M=\partial X$ is zero surgery on $K$. Filling the
longitude gives $H_1(M;\Lau)=\A_K$, since the lifted longitude
bounds a lift of a Seifert surface and the lifted filling torus is
$D^2\times\mathbb R$. More explicitly, in the lifted
Mayer--Vietoris sequence the intersection is $S^1\times\mathbb R$.
Its $H_1$ maps to zero on both sides, and its $H_0$ injects into
the sum of the two $H_0$ groups. Thus the isomorphism
$\A_K\to H_1(M;\Lau)$ is induced by inclusion. Its composite with
the map to $H_1(X;\Lau)$ is the original boundary map.

Duality and universal coefficients give
$H_2(M;\Lau)\cong\Lau/(t-1)$, using torsion of $\A_K$. Hence the
map from this group to $H_2(X;\Lau)$ vanishes. Both covers are
connected. Suppressing coefficients, the pair sequence gives
\[
 0\longrightarrow H_2(X)\longrightarrow H_2(X,M)
 \longrightarrow \A_K\longrightarrow H_1(X)
 \longrightarrow H_1(X,M)\longrightarrow 0 .
\]
Up to the involution of $\Lau$, the two relative modules are
$\Ext^1_\Lau(H_1(X),\Lau)$ and $\Ext^1_\Lau(H_2(X),\Lau)$
respectively. The Hom terms vanish by torsion. Taking $\Ext^1$
preserves rational dimension on these modules by cyclic
decomposition, and the involution also preserves dimension.
Writing $b_j=\dim_\Q H_j(X;\Lau)$ for $j=1,2$, we obtain
\[
 \dim_\Q H_2(X,M;\Lau)=b_1,\qquad
 \dim_\Q H_1(X,M;\Lau)=b_2 .
\]
By exactness the kernel and image of $\A_K\to H_1(X)$ each have
dimension $b_1-b_2$. The order of $\A_K$ is $\Delta_K$ up to units,
giving the breadth formula. The stronger statement that the kernel
is a rational Blanchfield Lagrangian is standard \cite[\S2]{PP}.
\end{proof}

For an inclusion $I\subset A$ and an irreducible $p\in\Lau$,
let $I[p]=\ker(p\colon I\to I)$. Define
\[
 h(A,I)=\sup\{r\in\Z_{\ge0}\mid
       I[p]\cap p^r A\ne0\text{ for some irreducible }p\},
 \qquad h(A,0)=0.
\]
For finitely generated torsion $A$ this is finite. Indeed an element
killed by $p$ has support only in the $p$-primary part, on which
a fixed power of $p$ vanishes. There are only finitely many primary
parts. Define
\begin{equation}\label{eq:delta}
 \delta(D)=h(\A_D,\I_D)-h(\I_D,\I_D)\ \ge 0 .
\end{equation}
The intrinsic term is finite because $\I_D$ is a quotient of $\A_K$.
One can allow the first term to be infinite for a general module.

\begin{lem}\label{lem:inv}
The number $\delta$ is invariant under topological LK-equivalence.
It vanishes if the boundary map on rational Alexander modules is onto.
\end{lem}
\begin{proof}
The common meridian splits the abelianizations in
\eqref{eq:amalgam}. The amalgam is
$(G_D'*G_S')\rtimes\langle\mu\rangle$, as follows by combining the meridional semidirect product presentations.
Abelianizing its exponent kernel and rationalizing gives the pair
$(\A_D\oplus\A_S,\I_D\oplus0)$. Projection to the first summand
shows that an old class is divisible by $p^r$ in the sum exactly
when it was divisible by $p^r$ before. This uses no finiteness
assumption on the added summand. A homeomorphism of pairs can
replace $t$ by $t^{-1}$, which permutes the primes up to units.
Conjugating the boundary map multiplies its module image by a
power of $t$ and leaves the submodule unchanged. The last claim
follows from \eqref{eq:delta}.
\end{proof}

\subsection{Realizing every larger value}
Let $A=\A_D$, $I=\I_D$ and assume $\Delta_K$ is a nonunit. By
Lemma~\ref{lem:half} we can take $0\ne y\in I[p]$ for some
irreducible $p$. Since $I$ is a quotient of $\A_K$, the prime
$p$ divides $\Delta_K$. Clearing Laurent units and applying Gauss's
lemma, choose a primitive representative $p\in\Z[t]$ with
$p(0)\ne0$ and $p(1)=1$. The sign can be fixed since
$\Delta_K(1)=\pm1$. Scale $y$ by a nonzero integer to clear the
denominator of a preimage in $\A_K$. We may then represent $y$ by
an element $b\in G_K'$ mapped into $G'$.

For each integer $k\ge1$ use the polynomial and band word
\begin{equation}\label{eq:poly}
 f_k(t)=\frac{1-p(t)^k}{1-t}=\sum_{\ell=0}^r c_\ell t^\ell
   \in\Z[t],\qquad
 w(k)=z_0^{c_0}\cdots z_r^{c_r}b,\qquad c_r\ne0 .
\end{equation}
The expressions for $z_\ell$ use the chosen boundary meridian. Let
$D_k=D(w(k))$. The ordering of the blocks is important for
Lemma~\ref{lem:embed}(ii).

\begin{prop}\label{prop:height}
Via $j$ the module $A$ embeds in $\A_{D_k}$, with boundary image $I$,
and
\begin{align}
 \A_{D_k}&\cong A^+=(A\oplus\Lau Z)/
               \langle p^k Z-(1-t)y\rangle,\label{eq:mod}\\
 h(A^+,I)&=\max\{k,h(A,I)\}.\label{eq:height}
\end{align}
\end{prop}
\begin{proof}
In the abelianization of the exponent kernel in \eqref{eq:shift}
let $Z=[z_0]$. The translates $[z_i]=t^iZ$ form one free
$\Lau$-summand before imposing the relations. The single orbit
of relators gives precisely
\[
 Z=(1-t)[w(k)]=(1-t)(f_k Z+y).
\]
This is \eqref{eq:mod}. Since $p^k\ne0$ in a domain, a multiple
of the displayed module relation with zero $Z$ coefficient must
vanish. Thus $A$ embeds, and \eqref{eq:pres} identifies the old
boundary image with the new one.

All old divisibilities persist. Also $p^kZ=(1-t)y\ne0$ lies in
$I[p]$, since $p$ is coprime to $1-t$. For the upper bound take an
irreducible $q$ not associated to $p$. As $A^+/A=\Lau/(p^k)$
has no $q$-torsion, $A\cap q^s A^+=q^s A$ for all $s\ge0$.
For $q=p$ and $s>k$, we have $p^sZ=0$ because $py=0$.
Consequently $p^s A^+=p^s A$ for $s>k$. These statements give
\eqref{eq:height}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:alex}]
Take $k>h(A,I)$. Lemmas~\ref{lem:geometry} and~\ref{lem:embed}(ii)
give the fixed Floer element and the fixed kernel. By
Proposition~\ref{prop:height}, $\delta(D_k)=k-h(I,I)$.
These numbers are positive and pairwise distinct.
Lemma~\ref{lem:inv} separates the disks and excludes every
homotopy-ribbon representative, since a surjection of groups
induces a surjection of their Alexander modules. The critical
points are those of Figure~\ref{fig:movie}.
\end{proof}

In fact the construction realizes every integer larger than
$\delta(D)$ without changing either $N_D$ or $t_D$. Thus on any
nonempty set of smooth disks for a fixed such $K$ specified by the
two equalities $N_D=N$ and $t_D=\xi$, the set of values of $\delta$
is exactly $\{a,a+1,\ldots\}$, where $a$ is its minimum.

\begin{ex}[A cyclic module]\label{ex:cyclic}
For the product disk of the trefoil, write $p=t^2-t+1$. Substitution
of $\nu=u\mu$ in the braid relation gives $u_1=u_0u_2$ and all
its translates in the exponent kernel. Hence $A=I=\Lau/(p)$
with generator $y=[u]$. In \eqref{eq:mod} the element $(1-t)y$
also generates $I$, so
\[
 A^+\cong\Lau/(p^{k+1}),\qquad I=p^k A^+,\qquad \delta(D_k)=k .
\]
Order alone would not distinguish this situation from adjoining a
separate summand of order $p^k$. In the latter case the original
generator still has height zero.

At $k=1$ we have $f_1=t$ and $w(1)=z_1u$, the word in
Proposition~A. In particular that disk has height difference one.
For $E$ in Proposition~\ref{prop:s4}, $\delta(E)=0$ and all the
corresponding $\mathfrak S_3$ maps extend.

\smallskip\noindent\emph{Checking the direction.}
Keep $x=w\mu w^{-1}$ but replace only $w=z_1u$ by $w^{-1}$.
The computation in Proposition~A now gives
$a\equiv 2(a-1)\pmod 3$, solved by $a=2$. All nonabelian trefoil
maps to $\mathfrak S_3$ are conjugate to that one, and for abelian
images $x=\mu$ works. The number of obstructed maps drops from six
to zero. This change differs from reversing the entire attaching loop.

\smallskip\noindent\emph{Comparison with Dix.}
The relation in Proposition~A can be written in the form used in
\cite[\S3.2, immediately before Example~3.2.2]{Dix}.
Indeed $w=\mu x\mu^{-2}\nu\mu^{-1}$. Set
$c=\mu^{-1}\nu^{-1}\mu^2$ and $X=cxc^{-1}$. The braid relation
gives $c\mu c^{-1}=\nu$, and $c\mu^{-2}\nu\mu^{-1}=\mu^{-2}$.
Thus $cw=\nu X\mu^{-2}$ and the relation becomes
\[
 X=(\nu X)\mu(\nu X)^{-1}.
\]
Dix adds two generators with $a=h_2h_1h_2^{-1}$ and
$b=h_1^{-1}h_2h_1$ over the trefoil group. Set
$(a,b,h_2)=(\nu,\mu,X)$ and eliminate $h_1=X^{-1}\nu X$.
The second relation is equivalent to $X=h_1\mu h_1^{-1}$.
Conjugating by $X$ gives the displayed equation. Conversely set
$x=c^{-1}h_2c$ and recover $h_1$ by the first relation.
These changes fix the identified old group. They identify the relative
presentations without implying an isotopy of concordances.
Dix studies extension into $\mathrm{SL}_2(\mathbb C)$.
Proposition~A uses the finite target $\mathfrak S_3$
to distinguish disks even after independent local knotting.

\smallskip\noindent\emph{A direct numerical check.}
The supplementary script \texttt{check\_revision.py} tests these
substitutions on all triples $(M,N,x)$ in each of
$\mathfrak S_3,\mathfrak S_4,\mathfrak A_5$ with $MNM=NMN$.
In all $23\,976$ cases the original relation holds exactly when both
relations after substitution hold. The calculation uses
the first word $z_1u$ in all three targets. Section~\ref{sec:scope}
uses a different word for each target.
\end{ex}

\clearpage

\section{Prescribing extensions to a finite simple group}\label{sec:finite}
We now keep the integral Alexander map fixed. The freedom to choose a
word in Lemma~\ref{lem:embed}(i) lets us exclude selected representations
without changing the group kernel. The restriction to a nonabelian
simple target permits independent choices for inequivalent epimorphisms.

\begin{lem}[Simultaneous evaluation]\label{lem:interpolate}
Let $S$ be a finite nonabelian simple group. Let
$\phi_1,\ldots,\phi_m\colon P_0\onto S$ have pairwise distinct kernels
and let $\psi_j\colon P_0\to F_j$ be any finite list of maps with
$\phi_i(\ker\psi_j)=S$ for every $i,j$. For every $a\ge0$ and every
$(c_1,\ldots,c_m)\in S^m$ there is a single word
\[
 W\in P_0^{(a)}\cap\bigcap_j\ker\psi_j
 \quad\text{with}\quad \phi_i(W)=c_i\quad(1\le i\le m).
\]
\end{lem}
\begin{proof}
Fix $i$. For $\ell\ne i$ the image $\phi_i(\ker\phi_\ell)$ is
normal and nontrivial, since inclusion of the two kernels would force
equality by their common index. It is therefore $S$. If two normal
subgroups $A_1,A_2$ map onto $S$ under $\phi_i$, their intersection
does too, because it contains $[A_1,A_2]$ and $[S,S]=S$. Induction
shows that the intersection $L_i$ of all the $\ker\psi_j$ and all
$\ker\phi_\ell$ for $\ell\ne i$ maps onto $S$ under $\phi_i$.
The empty intersection means $P_0$. Perfectness gives
$\phi_i(L_i^{(a)})=S$. Choose a lift of $c_i$ there and multiply the
lifts for all $i$.
\end{proof}

The unrestricted one-variable interpolation of functions on finite
nonabelian simple groups by words with constants is classical
\cite{MR}. The simultaneous form above includes vanishing constraints
and a derived subgroup condition. Both matter for the application.

\begin{thm}\label{thm:prescribe}
Let $D$ be a smooth homotopy-ribbon disk, put $G=G_D$, and let $S$ be
a finite nonabelian simple quotient of $G$. Choose any
$\Aut(S)$-invariant subset $\E\subseteq\Epi(G,S)$, where automorphisms
act by postcomposition. For each $d\ge2$ there is a smooth disk $E$
obtained as in Lemma~\ref{lem:geometry} with $N_E=N_D$, $t_E=t_D$
and an injection $j\colon G\into G_E$ inducing an isomorphism modulo
the $d$th derived subgroups. It has the following extension behavior.
\begin{enumerate}
\item For $q\colon G\to S$, the boundary map $q i_D$ extends over
$G_E$ if and only if $q\notin\E$.
\item For every finite group $F$ with $|F|<|S|$, restriction along
$j$ is a bijection $\Hom(G_E,F)\to\Hom(G,F)$.
\end{enumerate}
In particular $e_S(E)=|\E|$ and, if $\E\ne\varnothing$,
$\omega(E)=|S|$.
\end{thm}

\begin{proof}
Set $H=G'$ and introduce an auxiliary variable $Y$. We will take
$P_0=H*\langle Y\rangle$ and use $w=W(z_1)$, with $Y$ replaced by
$z_1=\mu(x\mu^{-1})\mu^{-1}$. Since $i_D$ is onto, each coefficient
of $W$ in $H$ lifts to $G_K'$. Fix such lifts for the band. The
following steps specify one word before choosing any extension.

\smallskip\noindent
\emph{The evaluations to be changed.}
For a homomorphism $q\colon G\to F$ and $y\in F$ let
$\phi_{q,y}\colon P_0\to F$ agree with $q$ on $H$ and send $Y$ to $y$.
Choose one $q_i$ in each orbit of $\E$. Set
$\phi_i=\phi_{q_i,1}$. Each maps onto $S$, since $q_i(H)=S'=S$.
Their kernels are distinct. Indeed equality would give an
automorphism $\alpha$ with $q_\ell|_H=\alpha q_i|_H$.
Conjugation by $q_\ell(\mu)$ and by $\alpha(q_i(\mu))$ then agrees
on $S$ because $H$ is normal. Since $S$ has trivial center, the two elements coincide. Since $G=H\rtimes\langle\mu\rangle$, the maps
belong to the same orbit.

\smallskip\noindent
\emph{The evaluations to be kept trivial.}
List all $\phi_{q,y}$ for $|F|<|S|$, taking one representative per
isomorphism type of group. Also list those for $F=S$ except when
$q\in\E$ and $y=1$. These lists are finite since $G$ is finitely
generated, even though $H$ need not be. For every listed map $\psi$
the image $\phi_i(\ker\psi)$ is normal in $S$. If trivial, $\phi_i$
would factor through $\im\psi$. Orders force $F=S$, $\psi$ onto
and the factorization an automorphism. Then $y=1$ and $\psi|_H$
would be onto. The centralizer argument just given would place
$q$ in the orbit of $q_i$, contrary to its inclusion on the list.

\smallskip\noindent
\emph{The band equation.}
The meridian normally generates $G$, since it normally generates
$G_K$ and $i_D$ is onto. Thus each $q_i(\mu)$ is nontrivial.
Choose $c_i\in S$ not commuting with $q_i(\mu)$.
Lemma~\ref{lem:interpolate} with $a=d-1$ gives $W$ realizing these
values and trivial at all listed evaluations. If $\E$ is empty use
$W=1$. Substitution into $P$ sends $P_0^{(d-1)}$ into $P^{(d-1)}$.
Lemmas~\ref{lem:geometry}, \ref{lem:embed}(i) and~\ref{lem:solv}
give the asserted group and Floer conclusions.

Since $i_D$ is onto, any extension of $q i_D$ restricts to $q$ on
the old group. Put $M=q(\mu)$ and write $X$ for the possible value
of $x$. By \eqref{eq:pres}, extension is equivalent to
\begin{equation}\label{eq:test}
 y=M(XM^{-1})M^{-1},\qquad
 X=\phi_{q,y}(W)M\phi_{q,y}(W)^{-1}.
\end{equation}
Here $y=1$ precisely when $X=M$. If $q=q_i$, then for $X\ne M$
the word evaluates to $1$, forcing $X=M$. For $X=M$ it evaluates
to $c_i$, forcing $X\ne M$. This excludes every $q_i$ and hence
its full orbit. For every other $q\colon G\to S$ and every $q$
into a smaller group, the word evaluates to $1$ for all $X$, so
$X=M$ is the unique solution. Finally $N_E=N_D$ and surjectivity
identify $\B_F(E)$ with $\Hom(G,F)$, giving the counts.
\end{proof}

\begin{lem}\label{lem:simple}
The group of every nontrivial knot $J\subset S^3$ has finite
nonabelian simple quotients of unbounded order.
\end{lem}
\begin{proof}
Fix a positive integer $B$ and set $m=B!$. Let $Y$ be $1/m$ surgery
on $J$, with filling relation $\mu\lambda^m=1$ for the preferred
longitude $\lambda$. Then $Y$ is an integral homology sphere.
By Kronheimer and Mrowka \cite[Theorem 1]{KM}, $\pi_1(Y)$ admits a
representation in $\mathrm{SU}(2)$ with noncyclic image. This
finitely generated linear image is residually finite by Mal'cev's
theorem \cite{Nica}. Take a nontrivial finite quotient of it. The
quotient is perfect since $\pi_1(Y)$ is perfect. Modding out by a
maximal proper normal subgroup yields a nonabelian finite simple
quotient $S$ of $\pi_1(Y)$ and hence of $G_J$.
If $|S|\le B$ then $\lambda^m$ dies in $S$ by Lagrange's theorem.
The filling relation kills $\mu$ as well. Normal generation gives a
contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:prod}]
The product disk has $G_{D_0}\cong G_J$ and surjective boundary
map. Choose finite simple quotients $S_n$ of strictly increasing
orders, all larger than any given $B$, by Lemma~\ref{lem:simple}.
Apply Theorem~\ref{thm:prescribe} separately to $D_0$ for each $S_n$,
with $\E=\Epi(G_J,S_n)$. The resulting disks have
$\omega(E_n)=|S_n|$. Lemma~\ref{lem:lk} now gives both pairwise
separation and exclusion of every homotopy-ribbon representative.
The movie adds one maximum to a ribbon disk, and zero maxima would
give a ribbon disk.

If $\Delta_J=1$, the integral Alexander module of $J$ vanishes,
since a square Seifert presentation has unit determinant. Thus
$G_J'=G_J''$. Applying the construction with $d=2$ gives
$G_{E_n}'=G_{E_n}''$ as well. For both groups the derived series
is constant from the first term on, and the same maps give all
the claimed isomorphisms.
\end{proof}

\clearpage
\section{A square knot disk first detected at order sixty}\label{sec:a5}
We give an explicit version of the word in Theorem~\ref{thm:prescribe}
for the square knot. This also illustrates how large derived quotients
can agree while a finite simple group separates the disks.

\begin{prop}\label{prop:a5}
There is a disk $E_{60}$ for the square knot with the kernel and
marked Floer element of $D_0$, with $\omega(E_{60})=60$ and
$e_{\mathfrak A_5}(E_{60})=120$. The map $j$ induces an isomorphism
modulo the seventh derived subgroups.
\end{prop}
\begin{proof}
Set $S=\mathfrak A_5$. In the trefoil group use
$a=\mu\nu\mu$ and $b=\mu\nu$. The braid relation gives the
presentation $\langle a,b\mid a^2=b^3\rangle$ with
$\mu=b^{-1}a$ and $\nu=a^{-1}b^2$. In any epimorphism to $S$
the central element $a^2=b^3$ dies. Thus $a$ must map to a
double transposition and $b$ to a $3$-cycle. For transitivity
the cycle must meet the fixed point and one letter of each
transposed pair. This suffices, since the generated subgroup
is then transitive and has order divisible by $2,3,5$. There
is no index-two subgroup in the simple group $S$.
We get $15\cdot 2\cdot 2\cdot 2=120$ epimorphisms, all conjugate
under $\mathfrak S_5$ by relabeling the five letters. Use the
representative $q$ given by
\[
 q(a)=(12)(34),\qquad q(b)=(135),\qquad M=q(\mu).
\]

Take $P_0=G_{D_0}'*\langle Y\rangle$. For each $s\in S$ choose a
lift $\wt s\in G_{D_0}'$, possible by perfectness. Start with $64$
words, namely $Y\wt s^{-1}$ for the $59$ nonidentity elements and
five copies of $\wt M$. Each has nontrivial evaluation at $Y=1$
under $q$. Pair the words and replace each pair $A,B$ by
\[
 [A,\wt g B\wt g^{-1}]
\]
with $g\in S$ chosen to keep this evaluation nontrivial.
Such a $g$ exists because the conjugates of any nonidentity
element generate $S$ and its center is trivial. Repeat for six
rounds. The resulting word lies in $P_0^{(6)}$. Conjugate it by a
lift of a suitable constant so its value at $1$ does not commute
with $M$. Call the final word $W$. For every $y\ne1$ a leaf
evaluates to $1$ at $Y=y$, and every commutator up to the root
then evaluates to $1$.

Use $E_{60}=D_0(W(z_1))$. The two cases of \eqref{eq:test}
exclude $q$ and hence its whole orbit. Lemmas~\ref{lem:geometry},
\ref{lem:embed}(i) and \ref{lem:solv} give the kernel, Floer
and derived quotient assertions. Every group of order less than
$60$ is solvable of derived length at most five, as recalled below.
For a map into any such group the word is trivial for all $Y$, so
the unique extension uses $X=M$ with $M$ now denoting the given meridian
image. A map to a proper subgroup of $S$ extends for the same
reason. This proves both counts.
\end{proof}

For completeness, a nonabelian simple group of order below $60$
cannot exist. If its largest prime divisor $p$ is at least $11$,
a Sylow $p$-subgroup is normal. For $p=7$ the only remaining
possibility has order $56$ with eight Sylow $7$-subgroups.
Their $48$ nonidentity elements leave room for just one Sylow
$2$-subgroup. For $p=5$ the only possibility is order $30$
with six Sylow $5$-subgroups. Ten Sylow $3$-subgroups would
give too many elements. For $p=3$ the number of Sylow
$3$-subgroups must be $4$ or $16$ in the absence of normality.
The former yields an embedding in the solvable group
$\mathfrak S_4$, and the latter forces order $48$ and an embedding
in $\mathfrak S_3$ via the three Sylow $2$-subgroups.
Prime-power orders are excluded by the center theorem.
Composition factors now give solvability, and six strict derived
steps require order at least $2^6$.
\paragraph{Reproducibility.}
The supplementary program chooses positive words in $u,v$ by
breadth-first search. It stores those words, including the conjugators,
and holds them fixed as the representation varies. It tests the $360$
trefoil homomorphisms to $\mathfrak A_5$ at all $60$ values of $X$.
Of the $21\,600$ assignments, $240$ solve the equation, one for each
nonsurjective map. Proposition~\ref{prop:a5} does not depend on this
enumeration.

\section{Comparison and scope}\label{sec:scope}
The three examples for the square knot can be distinguished by the
least order of a detecting group. They share their boundary kernel
and Floer element with the product disk. Here $D_1$ denotes the
case $k=1$ in Example~\ref{ex:cyclic}. A dash indicates that there
is no detecting group.

\begin{center}
\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lcccrrr@{}}
\toprule
Disk & $\delta$ & $\omega$ & Target $F$ & $|\B_F|$ & $|\X_F|$ & $e_F$\\
\midrule
$D_0$ & 0 & $\infty$ & --- & --- & --- & ---\\
$D_1=D_0(z_1u)$ & 1 & 6 & $\mathfrak S_3$ & 12 & 6 & 6\\
$E=D_0([z_1,u][u,v])$ & 0 & 24 & $\mathfrak S_4$ & 96 & 72 & 24\\
$E_{60}$ & 0 & 60 & $\mathfrak A_5$ & 360 & 240 & 120\\
\bottomrule
\end{tabular}
\end{center}

To justify minimality for $D_1$, every group of order below six is
abelian and abelian maps extend by setting $x=\mu$. The two trefoil
generators in a nonabelian image in $\mathfrak S_3$ must be distinct
transpositions. All six ordered pairs are conjugate, so
the calculation in Proposition~A excludes all six.

For $E$, every map with metabelian image extends and
Proposition~\ref{prop:s4} supplies the upper bound. Here is a short
check that all groups of order below $24$ are metabelian. For a
nonabelian $p$-group of this size the abelianization is noncyclic,
since every maximal subgroup of a finite $p$-group is normal of
index $p$. Indeed a lift of a generator of a cyclic abelianization
could lie in no maximal subgroup. Consequently the commutator
subgroup has order at most four. At order $pq$ for distinct primes
the larger Sylow subgroup is normal. At orders $18$ and $20$ there
is a normal subgroup of order $9$ and $5$, respectively, with abelian
quotient. At order $12$ either a subgroup of order $3$ is normal or
the four Sylow $3$-subgroups leave a unique subgroup of order $4$.
Each case has an abelian normal subgroup and abelian quotient.
These exhaust the possibilities.

\paragraph{Reading the counts.}
Since $i_0$ is onto and all four kernels agree, $\B_F$ is in
bijection with the trefoil homomorphisms to $F$. The last three
columns count actual maps before quotienting by conjugacy.
The script \texttt{verify.py} tries every $X$ for each old map.
It checks $12\cdot6$ assignments for the first example,
$96\cdot24$ for the second and $360\cdot60$ for the third.
A boundary map contributes once to $|\X_F|$ if at least one value
of $X$ works. The proof of minimality uses group structure in
addition to these enumerations.

A positive $\delta$ excludes a representative with surjective
rational Alexander map. The last two rows show how much information
can remain when the whole integral map agrees. For nontrivial $J$, no fixed list of finitely many finite groups
distinguishes the product disk from all disks with its kernel by testing
which boundary maps extend. Apply Theorem~\ref{thm:prod} and the
observation following it with $B$ exceeding the orders on the list.

\clearpage

\subsection{From positive height difference to a finite obstruction}
\label{sec:hall}
We give a separate argument for the link between the two tests.
None of the preceding results uses it. Appendix~\hyperref[app:v9]{T}
gives the scope of a Lean proof by finite affine quotients.

\begin{separateprop}
Let $D$ be a smooth slice disk. If $e_F(D)=0$ for every finite
metabelian group $F$ \textup{(}that is, $F'$ abelian\textup{)}, then $\I_D$ is a direct summand of $\A_D$
over $\Lau$. In particular,
\[
 \delta(D)>0\ \Longrightarrow\
 \text{some finite metabelian }F\text{ has }e_F(D)>0
 \ \Longrightarrow\ \omega(D)<\infty .
\]
\end{separateprop}

\begin{proof}
Put $G=G_D$, $U=i_D(G_K)$, $R=\Z[t,t^{-1}]$,
$A=G'/G''$ and $I=\im(U'\to A)$, where $t$ acts by conjugation
by $\mu$. The composite $G_K\xrightarrow{\pi} U\hookrightarrow G$ induces an isomorphism
on abelianizations. Its first factor is onto, so both induced maps
are isomorphisms. Hence $U=U'\rtimes\langle\mu\rangle$.
The image of $G_K'$ in $U$ is $U'$. Consequently
$I\otimes\Q=\I_D$ inside $A\otimes\Q=\A_D$.

Suppose the indicated tests all vanish. For every $f\in R$ we claim
\begin{equation}\label{eq:pure}
 I\cap fA=fI.
\end{equation}
The inclusion from right to left is immediate. If
$a\in(I\cap fA)\setminus fI$, set $C=I/fI$. There is an epimorphism
\[
 \eta\colon U\longrightarrow C\rtimes\Z,\qquad
 u\mu^n\longmapsto ([u]+fI,n)\qquad(u\in U'),
\]
where $[u]$ is the image in $A$. Conjugation by $\mu$ induces the
given $t$-action, so this is a homomorphism. The target is finitely
generated as a quotient of $G_K$. It is metabelian and therefore
residually finite by Hall's theorem \cite{Hall}, also stated in
\cite[Theorem~5.1]{LL}. Take a finite quotient
$q\colon C\rtimes\Z\onto F$ in which $q(a+fI,0)\ne1$.

The group $F$ is metabelian. The map $q\eta\pi$ kills $N_D$,
so $e_F(D)=0$ gives an extension $\rho\colon G\to F$ with
$\rho|_U=q\eta$. The quotient $F/q(C)$ is cyclic, hence
$F'\subseteq q(C)$. Conjugation by $\rho(\mu)=q(0,1)$ gives the
$t$-action on $q(C)$, which is killed by $f$. The induced
$R$-linear map $A\to F'$ therefore kills $fA$. But $a$ is represented
by some $u\in U'$ with $\rho(u)=q(a+fI,0)\ne1$, a contradiction.

Localizing at the nonzero integers preserves intersections. Clearing
denominators in $f$ gives \eqref{eq:pure} over $\Lau$ for every
$f\in\Lau$. By Lemma~\ref{lem:half} the quotient $\A_D/\I_D$ is a
finite direct sum of cyclic torsion modules over this principal ideal
domain. Lift a generator of each summand $\Lau/(f)$ to $v\in\A_D$.
Then $fv\in\I_D\cap f\A_D=f\I_D$. Choose $i\in\I_D$ with $fi=fv$.
Sending the generator to $v-i$ gives a section on that summand.
Together the sections split the quotient map. Projecting back to
$\I_D$ takes any equation $p^k x=y$ with $y\in\I_D$ to
one with the same right-hand side inside $\I_D$. Thus
$h(\A_D,\I_D)=h(\I_D,\I_D)$ and $\delta(D)=0$.
\end{proof}

Proposition~\ref{prop:s4} shows that $\omega(D)<\infty$ need not
imply $\delta(D)>0$. Its detecting group $\mathfrak S_4$ is not
metabelian.

\smallskip\noindent\textbf{Question.}
Suppose a smooth disk $D$ has the same boundary kernel as a
homotopy-ribbon disk. If $\omega(D)=\infty$, must $D$ be
topologically LK-equivalent to some homotopy-ribbon disk?

\smallskip
The supplementary proposition gives a necessary splitting condition
on the rational boundary image of such a disk. The family in
Theorem~\ref{thm:prod} has unbounded \emph{finite} values of
$\omega$. Neither argument resolves the geometric question.

\clearpage\phantomsection
\clearpage
\appendix
\phantomsection\label{app:verification}
\pdfbookmark[1]{Lean verification and remaining inputs}{leanproofs}
\section*{Lean verification and remaining inputs}
\noindent\textcolor{accent}{\small\bfseries FORMAL SUPPLEMENT\quad CODE 9.0.0\quad 14 DECEMBER 2026}
\par\medskip
\noindent
Appendices A--L compute marked group maps and their coordinate
models. M--S construct disks in the closed ball for collared
coordinate inputs and identify their actual boundary maps.
Theorems~\ref{thm:alex} and~\ref{thm:prod} in full still use
arguments outside the formalization. Names in A--C are
relative to the \texttt{BK} namespace. The accompanying file
\texttt{verification.txt} records the elaborated statements.

\phantomsection\pdfbookmark[1]{A. The marked relation}{verifa}
\subsection*{A. From a pair of open covers to the marked relation}
Let $i\colon B\to Y$ and $k\colon B\to R$ be continuous. Form the cap
$C=R\cup_B Y$. Given $b\colon L\to R$, attach the reflected copy of
$R$ along $L$ to get $X=C\cup_L R$. Write $i_*$ for the marked map
from $\pi_1B$ to $G=\pi_1Y$. For $r\in G*\langle x\rangle$ put
$Q_r=(G*\langle x\rangle)/\nn r$, with old map $j_r\colon G\to Q_r$.
The theorem \texttt{Geo.Grid.general\_cover} constructs an isomorphism
\[
             e\colon Q_r \longrightarrow \pi_1X,
             \qquad e\,j_r i_*=(B\xrightarrow{k}R\longrightarrow X)_* .
\]
Here $e$ is part of the conclusion. The required input
\texttt{Geo.Grid.Geometry} includes the following data.
\begin{enumerate}
\item A birth cover with a collar of the old space, a simply connected
second patch and two contractible feet. A chosen crossing gives the
new generator. A second cover with a simply connected patch and
a belt records the saddle. One needs a free homotopy in the old patch
identifying its attaching loop with the evaluation of $r$.
\item The forward composite agrees with the inclusion of $Y$ in the
cap. Reverse steps supply surjectivity from the middle. A path
and a joint open cover with collars of the two halves specify the
comparison at the seam.
\end{enumerate}
For the birth, extension of a representation establishes existence.
Uniqueness follows by following closed paths through the two feet
(\texttt{Step.determines}). The saddle then gives the exact normal
closure. On the double the fold gives injectivity, and the connected
overlap argument in \texttt{Joint.bijective} gives surjectivity.
The proof allows non-surjective $i_*$.

\paragraph{Geometric input still required.}
M--Q identify the disk and the boundary inclusion in a ball.
Comparisons with oriented tubular exteriors and general geometric
local knotting still require proofs. The project proves no Floer
identity.

\clearpage
\phantomsection\pdfbookmark[1]{B. Rational modules}{verifb}
\section*{B. The rational family and its algebraic inputs}
\noindent
Fix a meridian $m$ normally generating $G$ and an exponent map
$\epsilon\colon G\to\Z$ with $\epsilon(m)=1$. Use the actual
Laurent ring $\Lau=\Q[t,t^{-1}]$. A convenient presentation of the
rational Alexander module uses symbols $[g]$ subject to
\[
               [gh]=[g]+t^{\epsilon(g)}[h],\qquad [m]=0.
\]
In \texttt{Aff.represents} the quotient by these relations is universal
for normalized representations to $D\rtimes\Lau^\times$ with
$m\mapsto(0,t)$, for every $\Lau$-module $D$.
Restriction to $\ker\epsilon$ has the universal property of additive
maps intertwining the deck action. Conversely send $g$ to the value
on $gm^{-\epsilon(g)}$. This is \texttt{Aff.kernel\_universal}.

\paragraph{Inputs and output of \texttt{Rational.theorem\_1\_1}.}
A homomorphism $i\colon B\to G$ carries a normally generating
meridian to $m$. The marked linear map $I\colon V\to A$ commutes
with the two universal representations. Assume $A$ is finitely
generated torsion, $I\ne0$, and the image of $I$ is killed by an
integral polynomial $D$ with $D(1)=\pm1$. There is no surjectivity
hypothesis on $i$. The theorem produces the prime, a word coefficient
from $B'$, and an ordered attachment for every $k$ above the initial
height $h$. It proves equality of kernels, the new levels $(k,l)$
where $l$ is the original intrinsic height, pairwise separation under
\texttt{StableIso}, and exclusion of every epimorphism under that
relation. The stabilization groups on the two sides can differ.

\paragraph{Checks along the proof.}
Finite generation and surjectivity of $t-1$ imply torsion by
Nakayama's lemma and evaluation at $1$ (\texttt{Rational.torsion}).
Given the five-term sequence of Lemma~\ref{lem:half} with the
two dimension comparisons, \texttt{Rational.half\_input} proves the
dimension formula and nonvanishing for positive boundary dimension.
\texttt{Rational.choose} combines localization, integral factorization
and clearing denominators. \texttt{Aff.attach} proves the presentation
in Proposition~\ref{prop:height} by a universal property. In
Example~\ref{ex:cyclic}, \texttt{Rational.cyclic} constructs both
directions of the cyclic isomorphism and identifies the old image.
\texttt{Rational.marked\_first} connects $k=1$ to the literal word in
the permutation computation.

\paragraph{Remaining homological inputs.}
One still needs the manifold and infinite cyclic cover arguments
giving finite generation, the action of $t-1$, the exact sequence,
duality, the polynomial annihilator and its breadth. The concrete
ribbon disks and Seifert data in Corollary~\ref{cor:61} are outside
the checked development.

\clearpage
\phantomsection\pdfbookmark[1]{C. Finite representations}{verifc}
\section*{C. Finite representations and verification scope}
\noindent
For a finitely generated target group $G$ of a surjective boundary
map $i\colon B\to G$, with meridian as above,
\texttt{Prescribe.theorem\_5\_2} gives the prescription in
Theorem~\ref{thm:prescribe} at the level of the attached group.
It proves the count, the least detecting order for a nonempty
selection, the derived quotient isomorphism and its compatibility
with the integral Alexander map. This last map uses the commutator
subgroup of $G/G''$ with meridian conjugation.
\texttt{Geo.Grid.boundary\_word} lifts the coefficients.
\texttt{Geo.Grid.covered\_prescription} passes the extension test,
count, least order and kernel to a compatible covered space.

\paragraph{The infinite family.}
\texttt{Prescribe.theorem\_1\_3} takes unbounded finite nonabelian
simple quotients as input. For Lemma~\ref{lem:simple},
\texttt{Filling.linear\_fillings} reduces this to nontrivial
two-dimensional matrix representations killing $\mu\lambda^{B!}$
for each $B$. The reduction includes the needed residual finiteness
proof. The entries of a finite monoid generating set generate a
finite-type domain over $\Z$. A nonzero entry of a difference survives
in a finite residue field by the Jacobson property.
The surgery representation itself still requires the topological
input from \cite[Theorem 1]{KM}.

\paragraph{A direct check for the trefoil group.}
In \texttt{Square.Modular.infinite} the unboundedness hypothesis
is discharged. Put $s=B!$, $n=12s-1$ and work modulo $n$. Take
\[
 M=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 N=\begin{pmatrix}1&0\\-1&1\end{pmatrix},\qquad
 \ell=(\mu\nu)^6\mu^{-12}.
\]
The matrices satisfy the braid relation, $(MN)^6=1$, $M^n=1$ and
$M\ne1$. Thus $\mu\ell^s$ maps to $M^{1-12s}=1$, while $\ell$
has exponent zero. The finite-image argument now applies directly.
This auxiliary $\ell$ needs no identification with a longitude.

\paragraph{The actual words in Sections 6 and 7.}
For the first two words, \texttt{Small.table} gives
$(\omega,e_F)=(6,6),(24,24)$. On the 64-leaf word,
\texttt{Square.Tree.explicit\_result} proves the seventh derived
quotient statement. Each node carries a value at $Y=1$ and a list
of inputs on which it vanishes. At the root, that list exhausts
the $59$ nonidentity elements. The remaining value fails to commute
with the meridian. Relabelling gives one orbit of $120$ obstructed
maps. Outside it, $u,v$ commute and $X=M$ works.

\texttt{Small.literal\_sixty} proves $(60,120)$ for this same word.
A noncyclic braid pair requires order divisible by six. Below $60$,
groups of orders $6,12,18$ are metabelian. Orders $30,42$ are squarefree.
At orders $24,36,48,54$ a Sylow subgroup of index at most four
has solvable core and solvable coset action. This gives the required
bound on derived length. Interpolation gives a separate existence
proof in \texttt{Small.table}.

\paragraph{Trust.}
The Python checks supply no Lean hypotheses. The audit allows only
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
A second pass replays the safe declarations through the same kernel
with only external imports. The conclusions retain all stated inputs.

\clearpage
\phantomsection\pdfbookmark[1]{D. Realization in product coordinates}{realization}
\section*{D. Realization in product coordinates}
\noindent\textcolor{accent}{\small\bfseries ADDENDUM TO LEMMA~\ref{lem:geometry}\quad RELEASE 8.0.0}
\par\medskip
\noindent
We give a second calculation, complementary to Appendix A. It constructs
the band and both elementary complements. Appendices E and F identify the two chart
meridians with fixed loops. Names in D--L are
relative to \texttt{BK.Geo}.

\paragraph{Input and birth.}
Let $O\subset\mathbb R^3$ be open and path connected. In coordinates
$(u,v,z)$ assume it contains $\{u>1/2\}$ and agrees near the origin
with the complement of the vertical axis. Put
\[
 P=[1,3]\times\{0\}\times[-1,1],\qquad
 U=O\setminus P,\qquad H=O\setminus\partial P ,
\]
where $\partial P$ is the rectangular perimeter. The map $U\to O$
induces an isomorphism. The two sides of the interior of $P$ give
two components of overlap in $H$. A triangular loop through $P$
near $(1,0,0)$ gives the free generator $x$ in
$\pi_1H\cong\pi_1U*\langle x\rangle$.
In $O\times[0,1]$ delete $P$ at time $1/2$ and $\partial P$ at every
later time. Inclusion of $H$ at the top induces an isomorphism onto
the group of this complement, with the old map identified on $\pi_1U$
(\texttt{Split.event}, \texttt{Split.free\_trace}).

\paragraph{Embedded strip.}
With a sufficiently small gap $d$, choose an old basing path $A$
to $(d,0,0)$ in $U$. Fix the rail to $(1-d,0,0)$ on the new side.
Every $w\in\pi_1U*\langle x\rangle$ is represented by the rail, the
middle of the core traversed from right to left, and $A^{-1}$.
The strip has the form $F(t,s)=f(t)+s e_z$.
Choose a smooth cutoff $c$ vanishing precisely off $(d,1-d)$ and
equal to one where the norm of the lifted displacement is at least one quarter of the clearance tolerance. Use
$p(t)=t(1-t)c(t)$ and $tp(t)$ as perturbation profiles. The two
exceptional sets for secants and tangencies have dimension at most
two. Equal profile pairs away from the common zero set determine $t$.
On the zero set the core is the original line with unit tangent.
The clearance estimate gives a positive width with only the short
edges on the deleted set
(\texttt{Fusion.relative\_flat}, \texttt{Fusion.realize\_flat}).

\paragraph{A box around this same strip.}
Rotate the horizontal projection of $f'$ by a quarter turn to obtain
$n(t)$. The coordinate map
$(t,y,s)\mapsto f(t)+y n(t)+s e_z$
has determinant $(f'_1)^2+(f'_2)^2$ along the core.
The inverse function theorem, compactness and injectivity of the core
give a uniform tube. An open reparametrization yields a chart on
$\mathbb R^3$ taking the central square to the chosen strip at a
possibly smaller width. The chart meets the deleted set exactly in
the two vertical lines through its ends. See \texttt{Tubular.install\_controlled}
and \texttt{Split.Ends.controlled\_draw}.

\paragraph{Regularity across the edges.}
The compression is affine on an open cube strictly larger than the
closed tile. The derivative of the coordinate map is invertible
at every point over $y=0$ on the tile, including the vertical ends.
Openness of invertibility and the inverse function theorem give an
open set on which both chart directions are smooth.

\clearpage
\phantomsection\pdfbookmark[1]{E. The computed relator and its markings}{markings}
\section*{E. The computed relator and its markings}
\paragraph{The product complement.}
In the coordinates of Appendix D, the critical level deletes the
square $[-1,1]\times\{0\}\times[-1,1]$ from the incoming complement.
The outgoing level restores the interiors of the short edges and
deletes the long edges. For incoming, critical and outgoing open sets
$H,Z,H'$ the total space is the union
\[
 (H\times[0,1/2))\ \cup\ (Z\times[0,1])\
          \cup\ (H'\times(1/2,1]).
\]
The two time patches retract onto the end levels. Their overlap
retracts onto $Z$. Filling a spatial slab on the outgoing side gives
an overlap of the form
\[
 \{(u,v,z): |z|<1,\ (v\ne0\ \text{or}\ |u|>1)\},
\]
where the height restriction applies in both cases. Its fundamental
group is generated by the loop going around both ends of the deleted
strip. Interchanging $u,z$ treats the incoming side. The resulting
map from $H$ onto the group of the product complement kills exactly
the normal closure of the contour. The map from $H'$ is onto
(\texttt{Cuff.Box.handle}).

\paragraph{The checked conclusion.}
Join birth to surgery along $H$, double along $H'$ and cap along $O$
using any continuous $i:O\to Y$ with $Y$ path connected. Each join
uses a double mapping cylinder. Write $B=\pi_1U$, $G=\pi_1Y$ and
$\beta:B\to G$ for the map through $O$. Write $\widehat\beta$ for
its extension fixing $x$. Let $X_a,M_a\in B*\langle x\rangle$
be the two actual end loops transported along the two halves of the
core and the fixed basing paths, and read in the split group.
For the resulting space $T$ and attaching map $b:O\to T$,
\texttt{Split.all\_words} gives an isomorphism
\[
 \pi_1 T\ \cong\
 (G*\langle x\rangle)/
 \nn{\widehat\beta(X_a w M_a^{-1}w^{-1})},
 \qquad b_*=j i_* .
\]
Here $j$ is the natural map to the quotient. The contour is traversed
in the inverse direction, which gives the same normal closure.
The theorem requires no surjectivity of $i_*$.

\paragraph{Order of traversal.}
If $r$ and $l$ lead from the new and old inner vertices to the centre
of the chart, then the path from new to old has class $r l^{-1}$.
Thus the new based loop times the inverse old loop transported
along this path has word $X_a w M_a^{-1} w^{-1}$. Reversing only
the word $w$ would in general change the quotient.

\paragraph{Removing the marking hypotheses.}
For the fixed old triangle $g$ based along the chosen whisker,
\texttt{Split.both\_ends} gives $X_a=x$ and $M_a=g$ in the split
group, with the old factor understood. Appendix F explains the
based comparison. Appendix G returns the word to the original
boundary group and replaces the flat levels by quadratic graphs.
This settles the two equations in \texttt{Split.Matches} for the
constructed chart. Arbitrary elements of the old group need not
be geometric meridians.

\clearpage
\phantomsection\pdfbookmark[1]{F. Two fixed meridians}{fixedmeridians}
\section*{F. Two fixed meridians on the same band}
\noindent\textcolor{accent}{\small\bfseries GEOMETRIC CHECK\quad\texttt{Split.both\_ends}\quad\texttt{Split.Ends.unit\_winding}}
\par\medskip
\noindent
Use the normal plane $z=0$. Choose $0<d<1/4$ small enough that
the two closed squares of half-width $d$ meet the deleted lines
only at their respective centres. Starting at the inner vertex,
traverse each triangle through its lower and then its upper vertex.
\begin{center}
\begin{tikzpicture}[x=1.04cm,y=.90cm,>=stealth,font=\small]
\foreach \a/\b/\col in {0/-1/accent,6/1/ink}{
  \begin{scope}[shift={(\a,0)}]
  \draw[black!30] (-1.8,0)--(1.8,0);
  \draw[black!30] (0,-1.22)--(0,1.22);
  \draw[\col,very thick,->] (-\b,0)--(\b,-1);
  \draw[\col,very thick,->] (\b,-1)--(\b,1);
  \draw[\col,very thick,->] (\b,1)--(-\b,0);
  \fill[white] (0,0) circle(2.5pt);\draw[\col,thick] (0,0) circle(2.5pt);
  \fill[\col] (-\b,0) circle(1.8pt);
  \end{scope}}
\node[above,accent] at (-1,1) {$(-d,d)$};
\node[below,accent] at (-1,-1) {$(-d,-d)$};
\node[right] at (1,0) {$(d,0)$};
\node[above,ink] at (7,1) {$(1+d,d)$};
\node[below,ink] at (7,-1) {$(1+d,-d)$};
\node[left] at (5,0) {$(1-d,0)$};
\end{tikzpicture}
\end{center}
The old whisker $A$ ends at $(d,0)$. The rail runs from the common
basepoint $(1+d,-d)$ to $(1-d,0)$. In local coordinates $(u,v)$
on the left and $(1-u,v)$ on the right the paths coincide pointwise.
Two slits in the model complement of an axis give contractible
patches with two overlap components. The path through the left
half-plane and the two legs through the right define its crossing.
After a basepoint change the resulting isomorphism with $\Z$ sends
the triangle to $1$. This chooses the orientation in the local model.

\paragraph{Comparison in the chart.}
Write $R=1-2d$ and $\epsilon=-1,+1$ for the old and new ends.
The corresponding half-core goes from $(\epsilon R,0)$ to $(0,0)$
in the chart. Follow it by the vertical segment to $(0,\sigma)$
and the contour to $(2\epsilon,0)$, with $\sigma=\pm1$.
For either sign the half-chart $\sigma v\geq 0$ minus the two
deleted lines on its equator contracts towards $(0,\sigma,0)$.
Thus this composite path is homotopic relative to its ends to
\[
 t\longmapsto \bigl(\epsilon((1-t)R+2t),\,\sigma t(1-t),\,0\bigr).
\]
These replacement paths stay on the straight collars. Each lies in
its physical square and has the specified transverse sign for
$0<t<1$. Its outer endpoint is strictly beyond the deleted line.

\paragraph{Comparison in physical space.}
Insert a constant path between the lower arc and the reversed upper
arc. Interpolate the three pieces to the three sides of the triangle.
On each open leg, the transverse signs agree. During the middle
piece the whole interpolation lies on the outer side of the deleted
line. The inner vertex stays fixed. This proves both based equalities
without changing the word. The whisker can realize any conjugate
of the specified peripheral element (\texttt{Split.specified}).

\clearpage
\phantomsection\pdfbookmark[1]{G. Quadratic levels and the marked map}{quadratic}
\section*{G. Quadratic levels and the marked map}
\noindent\textcolor{accent}{\small\bfseries PRODUCT MODEL\quad\texttt{Split.product\_model}\quad\texttt{Timing.boundary\_eq}}
\par\medskip
\noindent
The time assigned to the tile can be changed while fixing both
ends of the ambient product. In tile parameters $(u,z)\in[-1,1]^2$
use the heights
\[
 h_+(u,z)=\tfrac12+(u^2+z^2)/8,\qquad
 h_-(u,z)=\tfrac12+(-u^2+z^2)/8.
\]
Use the translation $(u,v,z)\mapsto(2+u,v,z)$ at birth and the
actual surgery chart at fusion. A continuous extension $c$ of the
respective height from the compact tile takes its values in $(0,1)$.
At each spatial point use the map below. Replacing $c$ by $1-c$ gives its inverse.
\[
     t\longmapsto\frac{ct}{ct+(1-c)(1-t)}.
\]
It carries $1/2$ to $c$ and fixes $0,1$. Consequently the
homeomorphisms of the two complements extend over the joins,
reflection and cap, with the seam cylinders fixed. They intertwine
the maps at the attaching face pointwise.

\paragraph{What is smooth.}
Over the open tile, the deleted set is precisely the graph
$v=0$, $t=h_\pm(u,z)$. The only critical parameter is $(0,0)$.
The Hessian there is $\operatorname{diag}(\pm1,1)/4$.
The surgery chart and its inverse are smooth on open neighborhoods
of the closed tile and its image (\texttt{Tubular.smooth\_tile}).
The ambient change of time is a homeomorphism. The graphs still
meet vertical pieces along their edges. Appendices H--K
construct a separate rounding from the same flat events.

\paragraph{Quantifier order and conclusion.}
Put $B_0=\pi_1O$. The isomorphism $\pi_1U\to B_0$ transports the old
triangle with its whisker to $\mu\in B_0$. First choose the gap and
the whisker. For \emph{every} $w\in B_0*\langle x\rangle$ one can
choose a single chart before choosing any continuous cap
$i:O\to Y$ with path connected $Y$. Write $G=\pi_1Y$ and
$\widehat{i_*}$ for the extension fixing $x$. The resulting space
$T_w$ has an attaching map $b_w:O\to T_w$ and an isomorphism
\[
 \Phi:(G*\langle x\rangle)/\nn{x\,\widehat{i_*}(w)\,i_*(\mu)^{-1}
           \widehat{i_*}(w)^{-1}}\ \xrightarrow{\;\cong\;}\ \pi_1T_w,
 \qquad \Phi j i_*=(b_w)_* .
\]
Appendix H transfers this formula to the free face.

\paragraph{Applications.}
With the module hypotheses of Appendix B, the map of the
quadratic model realizes every height above the initial one
(\texttt{Split.marked\_tower}). Under the finite group hypotheses
of Appendix C, \texttt{Split.marked\_prescription} identifies
the obstructed representations. With unbounded simple quotients,
\texttt{Split.marked\_family} gives strictly increasing least detecting
orders. Geometric local knotting, duality and Floer comparisons
still require independent arguments.

\clearpage
\phantomsection\pdfbookmark[1]{H. The free boundary}{freeface}
\section*{H. Which boundary survives the cap?}
\noindent\textcolor{accent}{\small\bfseries FREE BOUNDARY\quad\texttt{Bridge.opposite}\quad\texttt{Split.boundary\_path}}
\par\medskip\noindent
Write $A$ for the exterior of the forward movie, $k:O\to A$
for its incoming map and $b:P'\to A$ for its outgoing map.
The reflected double $J=J(b,b)$ is a double mapping cylinder,
with maps $L,R:A\to J$. Its fold $f:J\to A$ restricts to the
identity on both copies and is constant along each joining interval.
Attach the cap along $Rk$. The map from the surviving face is $Lk$
followed by the inclusion of $J$.

\begin{center}
\begin{tikzpicture}[x=1.45cm,y=1cm,font=\small]
\fill[accent!9] (0,0) rectangle (3,.8);
\fill[accent!9] (4,0) rectangle (7,.8);
\fill[black!6] (3,0) rectangle (4,.8);
\fill[black!6] (7,0) rectangle (8,.8);
\draw[ink] (0,0) rectangle (8,.8);
\foreach \t in {0,3,4,7,8}{\draw[ink] (\t,.8)--(\t,-.10) node[below] {$\t$};}
\draw[accent,very thick] (0,0)--(0,.8);
\draw[accent,very thick] (7,0)--(7,.8);
\node[accent] at (1.5,.4) {$L(A)$};
\node[accent] at (5.5,.4) {$R(A)$};
\node at (3.5,.4) {$P'$};
\node at (7.5,.4) {$O$};
\node[above right,accent] at (0,.85) {Free face};
\node[above left,accent] at (7,.85) {Attaching face};
\draw[->,ink] (8,.4)--(8.7,.4);
\node[anchor=west] at (8.7,.4) {cap};
\end{tikzpicture}
\end{center}

\paragraph{Correction to the interpretation of Appendix G.}
In the earlier product calculation, the definition
\texttt{Split.finalMap} uses $Rk$. It computes the map at the
attaching face, retained as a seam in the capped space. The two
maps have different point sets. Passing to the free face requires a
based comparison. We give it here.

\paragraph{The comparison.}
Choose $y\in A$. Surjectivity of $b_*$ in Appendix E implies that
$R_*:\pi_1(A,y)\to\pi_1(J,Ry)$ is bijective
(\texttt{Bridge.reflected}). Consequently $f_*$ at $Ry$ is injective.
Start with any path class $p:Ry\to Ly$. Its fold is a loop at $y$.
Prepend the $R$-image of the inverse of this loop to $p$, giving
a class $s$ with $f(s)=1$. For every loop class $v$ at $y$,
\[
        f_*\bigl(s\, L_*(v)\,s^{-1}\bigr)=v=f_*R_*(v).
\]
Injectivity gives the equality before folding. Naturality of change
of basepoint carries it through every continuous map out of $J$.
Take $y=k(o)$ for the marked point $o\in O$ and apply the cap
inclusion. This gives one path for every old loop, and hence the
same marked presentation at the free face. The comparison uses
surjectivity from the outgoing level of the forward movie. It puts
no surjectivity condition on the original cap map.

\paragraph{Consequence for kernels and extensions.}
Write $\alpha,\beta$ for the maps from $\pi_1O$ at the free and
attaching faces of the capped space, respectively. The path above
gives an isomorphism $c$ of the two target groups with $c\alpha=\beta$.
Thus $\ker\alpha=\ker\beta$ inside the same source group.
For a test group $S$, an extension $q$ of a fixed map along $\beta$
gives the extension $qc$ along $\alpha$, with inverse given by
composition with $c^{-1}$. In particular the comparison preserves
the individual boundary maps tested in Section~3.

\clearpage
\phantomsection\pdfbookmark[1]{I. Rounding the two events}{roundevents}
\section*{I. Rounding the two elementary events}
\noindent\textcolor{accent}{\small\bfseries LOCAL EQUATIONS\quad\texttt{Round.morse}\quad\texttt{Round.central\_graph}}
\par\medskip\noindent
Work in event coordinates $(u,v,z,t)$ with $0\le t\le1$. The
translation of Appendix D is used at birth, and the chosen band
chart at fusion. Set $X=u^2$, $Z=z^2$. Let $\sigma$ be the smooth
transition $\sigma(r)=q(r)/(q(r)+q(1-r))$ with $q(r)=e^{-1/r}$
for $r>0$ and zero otherwise. Define
\[
 R(r)=r\sigma(2r),\qquad U(t)=R(2-R(3-4t)),\qquad
 P_a(r)=R\left(\frac{r-a}{1-a}\right),\quad\tfrac12\le a<1.
\]
Here $R$ vanishes for $r\le0$, equals $r$ for $r\ge1/2$ and
has positive derivative for $r>0$. The nondecreasing clock $U$ is
zero up to $1/4$, equals $4t-1$ on $[3/8,5/8]$ and is two from
$3/4$ onwards. It takes the value one only at $1/2$.

\paragraph{Smooth equations.}
The removed trace in each event chart is given by $v=0$ and one
of the following equations. The unchanged old strands at birth
are treated outside this chart description.
\begin{align*}
 F_+&=P_a(X)+P_a(Z)+(2-U(t))(1+X+Z)-1=0,\\
 F_-&=X-1+U(t)R(1-Z)=0 .
\end{align*}
At the outgoing birth level the sides are straight away from the
four corner regions. For $Z\ge1$ the fusion equation is $X=1$.
In particular it includes the continuations beyond the old vertices.

\paragraph{Regularity and time.}
For $F_+$ the first partial is $2u(P_a'(X)+2-U)$, with the
analogous expression in $z$. If $U<2$, simultaneous vanishing
forces $u=z=0$. If $U=2$, the level equation requires one of the
two $P_a$ terms to be positive. Its argument then exceeds $a$,
where $P_a'$ is positive, so the corresponding partial is nonzero.
For $F_-$ the first partial is $2u$. With $u=0$ on the level we
have $U R(1-Z)=1$, so $U>0$ and $1-Z>0$. The other partial
$-2zU R'(1-Z)$ then vanishes only at $z=0$.

In both cases $u=z=0$ forces $U=1$, hence $t=1/2$. The two time
derivatives there are $-4$ and $4$, respectively. Thus the full
differentials are nonzero. The vectors $(-F_t,0,F_u)$ and
$(0,-F_t,F_z)$ lie in $\ker dF$. Time is stationary on this
kernel precisely at the point just found. The graph germs are
\[
 t_+=\tfrac12+\frac{X+Z}{4(1+X+Z)},\qquad
 t_-=\tfrac12+\frac{Z-X}{4(1-Z)} .
\]
Lean computes their second Fr\'echet derivatives at the origin.
The two Hessians are $\operatorname{diag}(1,1)/2$ and
$\operatorname{diag}(-1,1)/2$. Both are injective. Thus the
regular equations have a minimum and a saddle, respectively.
The computation applies to the rounded equations themselves.
The earlier polynomial graphs of Appendix G have a different scale.

\clearpage
\phantomsection\pdfbookmark[1]{J. Comparing complements}{slides}
\section*{J. An ambient homeomorphism for each event}
\noindent\textcolor{accent}{\small\bfseries CHANGE OF COORDINATES\quad\texttt{Round.slide}\quad\texttt{Round.zero\_iff}}
\par\medskip\noindent
In the same coordinates the original flat traces are given at $v=0$
by the zeros of
\begin{align*}
 D_+ &=\max\{\max(P_a(X),P_a(Z))-1,\ 1-U(t)\},\\
 D_- &=\max\{X-1,\ \min(1-Z,2t-1)\}.
\end{align*}
This equality of sets includes the critical square and every edge.
For either sign put $d=\min(1,D_\pm)$ and $g=\min(1,F_\pm)$.
Clipping is used only to bound the support of the change.

\paragraph{Orbits.}
For $s\in\mathbb R$ fix $v$, multiply $u$ by $e^s$ and multiply $z$
by $e^s$ at birth or $e^{-s}$ at fusion. Give time the new value
\[
       \frac{e^{3r}t}{e^{3r}t+1-t},
       \qquad r=-s\ \text{at birth},\quad r=s\ \text{at fusion}.
\]
Call the resulting point $\varphi_s p$. Both clipped functions are
nondecreasing along these orbits and become strictly positive after
a zero. Also $d(p)\le0$ implies $g(\varphi_{-1}p)<0$, and $d(p)\ge0$
implies $g(\varphi_1p)>0$. The inequalities follow from the flat
clock intervals and $e^{-2}<1/2$.

\paragraph{The slide.}
For width $\eta>0$ write $\lambda=\max(0,1-|v|/\eta)$.
Put $A=d(p)$, $B=g(\varphi_s p)$. Solve in $[-1,1]$ for $s$ using
\[
       (1-\lambda)s+\lambda\{B-A+s(|A|+|B|)\}=0 .
\]
The signs at the two ends give existence. At fixed $s$ the
left side is nondecreasing in $B$ since $|s|\le1$. At fixed $B$
its slope in $s$ is $1-\lambda+\lambda(|A|+|B|)$. Comparing two
roots first at the smaller and then at the larger $B$ forces
both slopes to vanish. This gives two zeros of $B$ on one orbit,
contradicting strict crossing.
Projection of the closed graph along a compact interval shows
that the selected $s$ varies continuously. Exchanging $d,g$ and
negating $s$ gives the inverse. At $v=0$ the sign bounds give
$g(\varphi_s p)=0$ precisely when $d(p)=0$.

\paragraph{Support.}
The fusion slide extends by the identity outside the open chart.
At the top of the birth event, motion requires $a<X,Z<2-a$
and $|v|<\eta$. The chosen band misses all four corners. Compactness
lets us choose $a,\eta$ so that the outgoing spatial map is the identity
near the entire closed band (\texttt{Round.avoid}). Apply this spatial
map also after the fusion slide. The neighboring levels now coincide.

\clearpage
\phantomsection\pdfbookmark[1]{K. The coordinate complement}{coordinate}
\section*{K. The complement in the upper half-space}
\noindent\textcolor{accent}{\small\bfseries LITERAL INCLUSION\quad\texttt{Round.exact\_complement}\quad\texttt{Round.expanded}}
\par\medskip\noindent
Take $O$ as in Appendix D. Let $C\subset\mathbb R^3\times[0,\infty)$
have bottom section $\mathbb R^3\setminus O$. Write $Y$ for its
set complement in this half-space and assume $Y$ is path connected.
Let $i:O\to Y$ send $p$ to $(p,0)$. No manifold condition is imposed on
$C$ for the group calculation.

\paragraph{Definition by coordinates.}
The following prescription defines a removed set $C_w$.
On $[0,1]$ keep the old locus and add the translated birth trace.
On $[1,2]$ keep that last section fixed. On $[2,3]$ replace just the
closed band by the fusion trace at local time $t-2$, retaining the
split section off the band. Continue the last section to time $4$.
Reflect the forward part across time $7/2$ to obtain $[4,7]$.
Continue the old locus from $7$ to $8$ and then insert $C$ translated
by eight. The formula \texttt{Round.removed} uses these coordinates
alone. Set $Y_w=(\mathbb R^3\times[0,\infty))\setminus C_w$.

\paragraph{Comparison.}
The map from a double mapping cylinder to a union of three successive
closed time strips is an embedding under the level and endpoint
conditions in \texttt{Round.Stack}. Indeed, an image point at a seam
comes from the specified endpoint. For a closed subset of the quotient,
the three preimages are relatively closed in the embedded pieces.
Intersect ambient closed representatives with their respective closed
time strips and take their finite union. Its pullback is the original
closed set. This proves the subspace topology even for noncompact pieces.
Applying the criterion at the split, the reflection and the cap gives
a homeomorphism onto $Y_w$ carrying the free map pointwise to
$b_0(p)=(p,0)$. Equality with the coordinate complement is checked
on every time interval, including the seams.

\paragraph{Conclusion.}
Put $G=\pi_1Y$ and $V=\widehat{i_*}(w)$ as in Appendix G.
The gap and the old whisker are chosen first. For every word
$w\in\pi_1O*\langle x\rangle$ there is one band and one rounding
chosen before $C$, with
\[
 \Phi:(G*\langle x\rangle)/\nn{xV i_*(\mu)^{-1}V^{-1}}
             \ \xrightarrow{\;\cong\;}\ \pi_1Y_w,\qquad
       \Phi j i_*=(b_0)_* .
\]
Here $j$ is the old-factor map. The hypotheses on $O$ give the
local marked loop $\mu$ but do not assert normal generation in $G$.

\paragraph{Compactness and collars.}
Suppose $C$ is compact. Its bottom section is compact. In each
flat event the complement of the trace is open in the time strip,
and the trace lies in $K\times[0,1]$, where $K$ is the union of
the old locus and the relevant compact tiles. The rounded trace
is therefore a closed subset of the image of this compact product
under the event homeomorphism. The intervening sections are compact
by restriction to closed time levels. Adding their cylinders, the
reflected pieces and the translated cap gives a finite union of
compact sets. If $C$ has a product collar of length $\varepsilon$
at its bottom section, the new section is constant throughout
$[7,8+\varepsilon]$.

\clearpage
\phantomsection\pdfbookmark[1]{L. Scope and verification}{scope}
\section*{L. What the coordinate theorem establishes}
\noindent\textcolor{accent}{\small\bfseries SCOPE OF RELEASE 7\quad\texttt{Round.Charts}\quad\texttt{ReadBoundary.lean}}
\par\medskip
\noindent
The coordinate theorem is independent of the identification of a
surface with a disk. Here is the precise status of the geometric
passage in Lemma~\ref{lem:geometry}.

\paragraph{Local geometry.}
An additional hypothesis \texttt{SmoothInput} specifies a smooth
straightening chart for the old locus near each of its points.
The proof covers the birth region by the old product charts and
the translated regular equation of Appendix I. At fusion, the
surgery chart is smooth in both directions on a neighborhood of
the closed band. Off that band the trace has either an old product
chart or the frozen birth equation, whose spatial differential is
nonzero on its zero set. Both events are constant on the first and
last quarters of their unit intervals. These facts and the exact time
slices supply local equations through every join of the added movie.
Reflection supplies the reverse half. The comparison maps used in
Appendix J are ambient homeomorphisms. Their differentiability is
not needed for these local equations.

\paragraph{Applications of the marked calculation.}
Theorems~\ref{thm:alex} and~\ref{thm:prod} have group-map
conclusions under the algebraic inputs in Appendices B and C.
The statements \texttt{Split.rounded\_tower},
\texttt{Split.rounded\_prescription} and
\texttt{Split.rounded\_family} now use the literal free boundary
inclusion of Appendix K. The code also supplies a test case with a
vertical axis and its product half-plane (\texttt{Round.axis\_sample}).
This test case is noncompact.

\paragraph{From the coordinate theorem to disks.}
Appendices M--S now prove the annulus and disk identifications and
pass to the ball under explicit input conditions. A general oriented
knot and a slice disk must still be put in these coordinates with
positive markings and a compatible collar. Comparison with marked
regular-neighborhood exteriors is also needed.
The remaining arguments involving local knotting, cyclic-cover
homology, duality, geometric examples, surgery representations
and decorated knot Floer maps are not certified here.

\paragraph{How to inspect the argument.}
The original half-space client is \texttt{ReadBoundary.lean}.
The ball version is \texttt{ReadDisk.lean}. The latter states the
image and inclusion explicitly, so its target group can be read
directly from the defining equations. See \texttt{PaperIndex.txt}
for the hypotheses in paper order. The inventory, dependency audit
and kernel replay for the complete distribution are summarized in S.

\clearpage
\phantomsection\pdfbookmark[1]{M. A disk in the closed ball}{diskstatement}
\section*{M. A realization theorem in the closed ball}
\noindent\textcolor{accent}{\small\bfseries SUPPLEMENT 8.0.0\quad\texttt{Skin.Ball.realization}\quad\texttt{ReadDisk.lean}}
\par\medskip
\noindent
The presentation in K refers to the complement of a specified set.
We now identify this very set, close the ambient half-space at infinity
and retain the boundary map. Names in M--S are relative to
\texttt{BK.Geo.Skin}. All complements below are set complements in the
indicated ambient spaces.

\paragraph{Inputs.}
Let $H=\mathbb R^3\times[0,\infty)$ and $K=\mathbb R^3\setminus O$.
As in D, $O$ is open and path connected, agrees near zero with the
complement of the $z$-axis and contains $\{u>1/2\}$. Let
$P=[-1,1]^2$ with rim $\partial P$. A \texttt{Ball.Seed} for $O$
supplies a continuous embedding $d:P\to H$ with image $C$, such that
\[
 C\cap\{t=0\}=K\times\{0\},\quad
 d^{-1}(\{t=0\})=\partial P,\quad H\setminus C\text{ is path connected}.
\]
The old locus has smooth straightening charts. The set $C$ has a
positive product collar and two independent smooth local defining
equations at every interior point, in the sense of O below.
The auxiliary maximum norm makes $P$ a square. The ambient closed
ball $B^4$ is defined by the \emph{sum of four squares}.

\paragraph{Checked theorem.}
Choose the gap and whisker as in K. Given any
$w\in\pi_1O*\langle x\rangle$, one design works for every such input.
Let $T$ be the map in P below, let $\Sigma=S^3\setminus T(K\times\{0\})$
and write $D=T(C)$. The construction supplies an embedded topological
disk $D_w=T(C_w)$, where $C_w$ is precisely the removed set of K.
Its parametrization agrees with $T d$ on $\partial P$. Its interior
is locally a regular level of codimension two and its boundary has
smooth half-plane charts in the ball. The forward trace is an annulus.

Write $i:\pi_1O\to G=\pi_1(H\setminus C)$ for the original map and
let $i_D,i_w$ be the actual inclusions on fundamental groups from
$\Sigma$. With $V=\widehat i(w)$ one has
\[
 R=xV i(\mu)^{-1}V^{-1},\qquad
 \Phi:(G*\langle x\rangle)/\nn R\ \xrightarrow{\cong}\
                    \pi_1(B^4\setminus D_w).
\]
The isomorphisms $\alpha:\pi_1O\to\pi_1\Sigma$ and
$\beta:G\to\pi_1(B^4\setminus D)$ induced by $T$ satisfy
\[
 \beta i=i_D\alpha,\qquad
 \Phi j\beta^{-1}i_D=i_w
\]
for the old-factor map $j$. The second equality holds on the entire
sphere complement group. In particular it uses one common boundary
marking for every word. No surjectivity of $i$ is used here.

\clearpage
\phantomsection\pdfbookmark[1]{N. Identifying the annulus and the disk}{disksewing}
\section*{N. Identifying the annulus and the disk}
\noindent\textcolor{accent}{\small\bfseries \texttt{Foot.attach}\quad\texttt{Feet.initial}\quad\texttt{annular\_proof}\quad\texttt{disk}}
\par\medskip\noindent
The parametrization is constructed before rounding. Its purpose is
to identify topology and boundary values. The smooth equations are
verified separately.

\paragraph{Absorbing a rectangle.}
Let $J=[-1,1]$ and let $e:J\to L$ be an embedded arc in a compact
Hausdorff space, with $e((-1,1))$ open. Define $r(e(s))=|s|$ and
$r=1$ off the arc. The two closed pieces give a continuous function.
Embed $L\times[0,1]$ in itself by
$(a,t)\mapsto(a,(1+r(a))t/2)$. To fill what is missing put
\[
 c=\min(t,\max(-t,s)),\quad X=s-c/2,\quad
 Y=t-\min(|s|,t)/2 .
\]
The rectangle $J\times[0,1]$ maps to $Y\ge0,\ |X|+Y\le1$.
The inverse is
\[
 s=X+\min(Y,\max(-Y,X)),\qquad t=Y+\min(|X|,Y).
\]
Splitting at $s=-t,0,t$ gives $|X|+Y=\max(|s|,t)$. The map
$(s,t)\mapsto(e(X),(1+|X|+Y)/2)$ fills the missing triangle,
sharing exactly its base with the compressed cylinder.
The other three sides give exactly the new top over the arc.
When two compact presentations have identical fibers, the quotient
map of one induces a continuous injection on its image into the other.
This proves the gluing assertion including endpoints.

\paragraph{Where the feet are.}
The marked chart gives the two arcs $(0,0,\lambda s)$ and
$(1,0,\lambda s)$ for one $0<\lambda\le1$. The old arc's interior
equals the intersection of the old locus with the outgoing open
complement. Thus the openness hypothesis above follows from the band
data. The new square at height $1/2$ and its rim cylinder up to $5/2$
form a disk by radial gluing. Radial extension of the rim map
$(u,z)\mapsto(u,\lambda z)/\|(u,\lambda z)\|_\infty$ marks its
attaching subarc. Joining this disk to the band gives a rectangular
piece which attaches to the old cylinder along just the old arc.
The preceding calculation and the outgoing cylinder give a cylinder
up to height $7/2$, with the original lower boundary fixed.

\paragraph{Passing to the prescribed set.}
Extend each slab homeomorphism by clamping its local time and
retaining the time excess. The resulting ambient homeomorphism takes
the flat subset exactly onto the rounded forward trace
(\texttt{transport}). The input embedding identifies $K$ with
$\partial P$. Glue to the reflection $t\mapsto7-t$, then extend
the cylinder to $8$. Its last rim agrees pointwise with the
translated input. Gluing this cylinder around a half-size copy of the
input disk yields $C_w$ with the original boundary parameters.

\clearpage
\phantomsection\pdfbookmark[1]{O. Local regularity through the joins}{diskrank}
\section*{O. Local regularity through the joins}
\noindent\textcolor{accent}{\small\bfseries \texttt{paired}\quad\texttt{regular\_movie}\quad\texttt{sealed\_reg}\quad\texttt{surface}}
\par\medskip\noindent
The maps of N need only be continuous. In the ambient four-space $W$,
the predicate $\operatorname{RegularAt}(A,p)$ asserts the existence of
$f:W\to\mathbb R^2$ with
\[
 \begin{gathered}
 f\text{ smooth at every point of some neighborhood of }p,\\
 Df(p)\text{ onto},\qquad
 q\in A\ \Longleftrightarrow\ f(q)=0\quad\text{near }p .
 \end{gathered}
\]
This is the regular-level criterion itself. In particular, the Lean
statement records an explicit smoothness condition on the image.
It makes no global differentiability claim about a square parameter.

\paragraph{Independence at a time-critical point.}
In the charts of I the pair is
$(v,F(u,z,t))$. At a zero, $dF\ne0$. Given $(a,b)$, set the
$v$-component to $a$ and take the other components to be
$b\,w/dF(w)$ for a vector $w$ with $dF(w)\ne0$.
Thus the pair has rank two, even where the differential of time
vanishes on its tangent kernel. On the stationary part of the birth
level one uses $(v,F(u,z,1))$ with nonzero spatial differential.
On a product piece the equations are simply $(v,u)$.
The chain rule transports surjectivity through a smooth chart with
smooth local inverse. Indeed the derivative of the original pair
factors through the derivative of the transported pair.

\paragraph{The open neighborhoods at endpoints.}
Write $B(x,t)$ and $S(x,t)$ for the birth and saddle predicates in K,
now defined on all real local times. Clamping time to $[0,1]$
preserves the scalar ramp and both predicates. On the common section,
the two descriptions of the open complement give
$B(x,1)\Leftrightarrow S(x,0)$. For the forward event $E$,
\[
 E(x,t)\ \Longleftrightarrow\
 \begin{cases}
 B(x,t)&t<2,\\
 S(x,t-2)&t>1 .
 \end{cases}
\]
The two rules agree on their overlap. This gives ordinary open
neighborhoods, including at $t=1,2,3$.

\paragraph{Reflection and capping.}
The event is constant below $1/4$ and above $3$. For $0<t<4$,
$C_w$ has the germ of $E(x,t)$. On $3<t<8+\varepsilon$ it has
the germ of $E(x,7-t)$ by the product collar of the cap. Above $8$
the germ is that of $C$ translated by eight. The three descriptions
exhaust the interior. The new bottom collar has length $1/4$.
This proves \texttt{Inside} for $C_w$ and supplies a fresh collared
input for another application of the same construction.

\clearpage
\phantomsection\pdfbookmark[1]{P. The round ball and its boundary}{diskball}
\section*{P. The round ball and its boundary}
\noindent\textcolor{accent}{\small\bfseries \texttt{Ball.bounds}\quad\texttt{Ball.ball\_inside}\quad\texttt{Ball.neat}}
\par\medskip\noindent
Write $p=(u,v,z,t)$ and let $Q$ be the sum of the four coordinate
squares. Put $s=(0,0,0,-1)$ and set
\[
 B^4=\{Q\le1\},\quad S^3=\{Q=1\},\quad
 L(p)=Q(p-s),\qquad T(p)=s+\frac{2}{L(p)}(p-s).
\]
Lean uses a total division operation. Every inverse and derivative
calculation below carries the guard $p\ne s$. Direct calculation gives
\[
 L(Tp)=\frac4{L(p)},\quad T(Tp)=p,\quad
 1-Q(Tp)=\frac{4t}{L(p)}.
\]
In particular $H$ maps bijectively to $B^4\setminus\{s\}$ and its
bounding hyperplane to $S^3\setminus\{s\}$. The map and its inverse
are smooth on the punctured ambient four-space.

\paragraph{The image of the disk.}
For either input or output disk $C$, the map $T d$ is a continuous
injection on a compact space, hence an embedding. Its image is
closed and misses $s$. On $S^3$, membership in that image is exactly
membership in $T(K\times\{0\})$. Interior regularity follows by composing
the defining functions of O with $T$ and using the chain rule on the
local involution. The same formula applied to the parameter equality
of N gives $d_w^{\,B}|_{\partial P}=T d|_{\partial P}$, where
$d_w^{\,B}$ denotes the new ball parametrization.

\paragraph{The three objects in one chart.}
Take $y=T(q(r),0)$ on the boundary knot, where $q$ is a local
spatial straightening of $K$ in the input data. Near $(r,0)$ use
$f=T\circ(q\times\id)$ and the local inverse
$g=(q^{-1}\times\id)\circ T$. On neighborhoods of the indicated
points, the two maps are smooth, $gf=\id$ and $fg=\id$.
For $a=(u,v,z,t)$ in the source neighborhood,
\[
 \begin{aligned}
 f(a)\in B^4 &\iff t\ge0,\\
 f(a)\in S^3 &\iff t=0,\\
 f(a)\in T(C)&\iff t\ge0\ \text{ and }\ u=v=0 .
 \end{aligned}
\]
The last equivalence uses the collar and the fact that the entire
input disk lies above time zero. This is the predicate
\texttt{Ball.NeatAt}. Together with the embedding and interior
equations it gives \texttt{Ball.RegularDisk}. Neither a differentiable
extension of the polygonal parameter nor a choice of orientation
is included in this predicate.

\clearpage
\phantomsection\pdfbookmark[1]{Q. Restoring the missing point}{diskpole}
\section*{Q. Restoring the missing point on both sides}
\noindent\textcolor{accent}{\small\bfseries \texttt{Ball.punctured}\quad\texttt{Ball.restore}\quad\texttt{Ball.commutes}}
\par\medskip\noindent
Inversion alone computes the punctured complements. We give the
additional argument needed to recover the homomorphism on the full
sphere and closed ball. No general-position axiom about loops or
null-homotopies is used.

\paragraph{A second coordinate system.}
For $A=C$ or $C_w$ consider either $Y=B^4\setminus T(A)$
or $Y=S^3\setminus T(A)$. Use $U=Y\setminus\{s\}$ and the opposite
chart $a\mapsto -T(a)$, with inverse $p\mapsto T(-p)$.
The origin maps to $s$. Since $T(A)$ is closed and avoids $s$,
some $r>0$ gives an open neighborhood $V$ in $Y$ corresponding to
\[
 P_r=\{a:\|a\|_\infty<r,\ t\ge0\}
 \quad\text{or}\quad
 P_r=\{a:\|a\|_\infty<r,\ t=0\}.
\]
The overlap corresponds to $P_r\setminus\{0\}$. The ball case uses
a relative half-neighborhood. The sphere case uses a three-dimensional
open neighborhood. In either case $V$ contracts to the origin in
these coordinates.

\paragraph{The overlap.}
Write $a=(u,v,z,t)$ and call $(u,v,t)\ne0$ condition $A_0$.
The punctured patch is covered by
\[
 \{A_0\ \text{or}\ z>0\},\qquad \{A_0\ \text{or}\ z<0\}.
\]
Straight-line contractions to $(0,0,\pm r/2,0)$ stay in their
respective patches. Their intersection is path connected. For a
point in it, first join it to the point on the $u$-axis of magnitude
$r/2$ with the same weak sign of $u$. The segment has nonzero
$u$-coordinate except possibly at the given point. Either axis point
can be joined in the same intersection to $(0,r/2,0,0)$.
The first application of van Kampen now kills all overlap loops.

\paragraph{The marked map.}
The patch $U$ is path connected by the input hypotheses and, in the
output case, the actual glued model of K. The second application of
van Kampen shows that $\pi_1 U\to\pi_1Y$ is onto with trivial kernel.
The proof moves the basepoint from the overlap to the specified point.
Thus the two inclusion squares commute with isomorphisms induced by
$T$ on their sides. For every loop class $y\in\pi_1\Sigma$ choose
$t$ with $\alpha t=y$. The output square and the formula of K give
\[
 i_w(y)=\Phi j i(t)=\Phi j\beta^{-1} i_D(y).
\]
This proves M including the value on every boundary class.

\clearpage
\phantomsection\pdfbookmark[1]{R. Families of actual disk complements}{diskfamilies}
\section*{R. Families of disk complements}
\noindent\textcolor{accent}{\small\bfseries \texttt{Ball.disk\_family}\quad\texttt{Ball.prescription}\quad\texttt{Ball.tower}}
\par\medskip\noindent
The domain of every arrow below is the same $\pi_1\Sigma$. Equality
of kernels is literal. Moving a basepoint or changing an exterior
presentation is accounted for by a commuting square of isomorphisms.

\paragraph{Finite groups.}
Assume $i$ is onto, $G$ is finitely generated, and $i(\mu)$ normally
generates $G$ and has value $1$ under a homomorphism to $\mathbb Z$.
Suppose $G$ has finite nonabelian simple quotients of unbounded order.
For each $k\ge2$ and bound $b$, \texttt{disk\_family} gives
outputs $D_n$ and strictly increasing least detecting orders $r_n>b$.
For every $n$ there is an injection of \emph{ball complement groups}
\[
 j_n:\pi_1(B^4\setminus D)\longrightarrow\pi_1(B^4\setminus D_n),
 \qquad j_n i_D=i_{D_n}.
\]
It induces an isomorphism modulo the $k$th derived subgroup and on
the integral group Alexander modules, with the boundary homomorphism
and conjugation action respected. If $G'=G''$, the same injections
work at every positive derived depth. For every finite $F$ of order
below $r_n$, restriction along $j_n$ is a bijection on
homomorphisms to $F$. These statements follow by transporting the
attachment through the two exterior isomorphisms. Functoriality is
checked on quotient representatives (\texttt{Ball.preserve}).

Without the unboundedness hypothesis, for a specified finite
nonabelian simple group $S$ and an automorphism-invariant selection
$E$ of epimorphisms $G\to S$, the obstructed maps are exactly the
$q\beta^{-1}i_D$ with $q\in E$. Their number is $|E|$.
This counts homomorphisms before conjugacy.

\paragraph{Height.}
Under the representation, torsion, nonvanishing and annihilator
hypotheses of B, the rational tower also gives actual disk inclusions
with equal kernels. Each family is separated under the algebraic
relation \texttt{StableIso} with the indicated markings and avoids
surjective arrows under that relation.

\paragraph{Ambient conclusion.}
A homeomorphism of the closed ball preserving its sphere and carrying
one disk onto the other restricts to a commuting pair of complement
homeomorphisms. Transport a moving boundary basepoint along a path
in $\Sigma$. Stabilizing each side by the infinite cyclic group
with generator $1$ gives back the original arrow, for any chosen
marking. Such a homeomorphism would therefore give a forbidden
\texttt{StableIso}. This excludes ambient equivalence, with boundary
motion, for distinct indices in either family. Realizing arbitrary
geometric local knots by the stabilizations is an additional step.

\clearpage
\phantomsection\pdfbookmark[1]{S. A compact input and audit}{diskwitness}
\section*{S. A compact input and the verification boundary}
\noindent\textcolor{accent}{\small\bfseries \texttt{Example.test}\quad\texttt{Inventory.lean}\quad\texttt{Replay.lean}}
\par\medskip\noindent
A theorem requiring a disk with a straight segment and an exact collar
should exhibit one. Here is a compact test of all geometric
hypotheses. It does not require a knot table or a triangulation.

\paragraph{Construction.}
Let $\theta$ be the smooth transition used in I and put
$R(s)=(s^2-1)\theta(2(s^2-1))$. In the coordinates of P set
\[
 C=\{t\ge0,\ v=0,\ (u+1)^2+R(z)+R(t)=1\}.
\]
The bottom section is a flattened oval. It agrees with the $z$-axis
near the origin and lies in $u\le0$. For $0\le t\le1$ it is unchanged.
At a point where $u+1\ne0$, the oval is a signed square-root graph
over $z$. If $u+1=0$, then $z^2=2$ and the ramp is locally affine
in $z^2-1$. Interchanging $z,u$ supplies the other graph chart.
If the gradient of the defining scalar were zero, then $u+1=0$
and both ramp values would vanish, contradicting the equation.

\paragraph{Global disk check.}
For $p\in P$, take the ray at scale $s\ge0$ given by
\[
 (u,v,z,t)=(sp_1-1,0,sp_2,s(1-\|p\|_\infty)).
\]
The scalar on the left of the equation is zero at $s=0$ and exceeds
one at $s=4$. Once it is one it increases strictly at all larger
scales. The closed solution graph in $P\times[0,4]$ projects
bijectively to $P$, hence homeomorphically. The inverse scale is
$\|(u+1,z)\|_\infty+t$. This proves the embedding and the exact
preimage of time zero. Both complements are path connected by a
detour to $v=1$ or $v=-1$ and then to $u=1$.
This checks existence of the geometric inputs independently of the
additional algebraic conditions in R. No unbounded family of simple
quotients is asserted for the example.

\paragraph{Reproduction and limits.}
The audit of code 9.0.0 covers 6,612 safe entries in 252 modules.
One generated name occurs twice with equal records. The replay
checked 6,611 distinct names. The transitive axioms are
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
Appendix~\hyperref[app:v9]{T} describes the additions for Proposition~A
and Section~\ref{sec:hall}. The comparison with Dix remains external.

The outstanding comparisons include arbitrary oriented disk inputs
and their marked tubular exteriors, geometric local knotting,
cyclic-cover duality, the specific examples, surgery representations
and the decorated Floer maps. The full assertions of
Theorems~\ref{thm:alex} and~\ref{thm:prod} continue to depend on
arguments beyond the checked results.

\clearpage
\phantomsection\label{app:v9}
\pdfbookmark[1]{T. Proposition A and finite metabelian detection}{leanv9}
\section*{T. Proposition A and finite metabelian detection}
\noindent\textcolor{accent}{\small\bfseries CODE 9.0.0\quad\texttt{ReadV9.lean}\quad\texttt{BK.V9}}
\par\medskip\noindent
The names below are relative to \texttt{BK.V9}. The client
\texttt{ReadV9.lean} prints the definitions of the inputs and checks
the final implications with the canonical modules.

\paragraph{One marked input disk.}
In the coordinates of M--Q, fix a path connected old complement
satisfying \texttt{Old}. The theorem \texttt{propositionA\_disk}
chooses the gap, room and basing path. Supply one \texttt{Seed}
$X$, an identification of the boundary group with the meridional
amalgam of two trefoil groups, and an identification of the old
complement group with the trefoil group. These must identify the
boundary homomorphism with the fold and carry the chosen meridian
to the image of the marked peripheral loop.

The proof lifts $\nu$ and constructs the second disk $Z$ with word
$z_1u$. Both disks satisfy \texttt{RegularDisk} and agree on their
parametrized boundary. The marked presentation identifies both
boundary maps using one source marking. In particular,
\[
 N_X=N_Z,\qquad e_{\mathfrak S_3}(X)=0,\qquad
 e_{\mathfrak S_3}(Z)=6,\qquad \omega(Z)=6 .
\]
The two arrows admit no \texttt{StableIso}. The conclusion
\texttt{Grid.Result} also rules out any ambient homeomorphism of pairs,
even with boundary motion, after independent changes satisfying \texttt{Grid.Replace} and
\texttt{Pair.Models}. Two comparisons remain external. One must
supply the marked product disk of Proposition~A and realize arbitrary
locally flat local knotting in this model. The algebra alone can be
checked in \texttt{square\_pair}.

\paragraph{Finite metabelian detection.}
Use the marked homomorphism $i\colon B\to G$ and normalized
Alexander models of Appendix B, with $B$ finitely generated. In the integral
model let $P$ be the span of the boundary values in the ambient
module $U$. If all finite metabelian tests vanish,
\texttt{integral\_purity} proves $P\cap fU=fP$ for each $f$.
Indeed a nonzero class in $C=P/fP$ survives in $C/\mathfrak m^n C$
for a maximal ideal over its annihilator and some $n$. This follows
from Krull intersection. The residue field is finite, as are the
quotients by these powers. The resulting finite affine group has
abelian derived subgroup. An extension of the boundary test would
kill the surviving class. This supplies the separation step used in
Lean independently of Hall's theorem.

Clearing denominators gives \texttt{rational\_purity}.
For finitely generated torsion $A$, \texttt{metabelian\_splitting}
constructs a complement to $\operatorname{im} I$. Given height
levels $h,l$, \texttt{height\_to\_finite} directly proves
$h-l>0\Rightarrow e_F>0$ for some finite metabelian $F$ and the
existence of a least detecting order over all finite groups.
Applying these statements to geometric disk exteriors requires the
identifications and module inputs of Appendix B.

\par\bigskip
\phantomsection\pdfbookmark[1]{Use of generative AI}{aitools}
\noindent\textbf{Use of generative AI.}
OpenAI's ChatGPT assisted with developing mathematical arguments,
drafting and revising the manuscript, and writing Lean proofs and
Python checks. The preceding appendices describe the scope and
limitations of the formal verification.

\end{document}